\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={From quiver attractors to sheaf DT invariants on local toric del Pezzo surfaces},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\MM}{\mathfrak M}
\newcommand{\BB}{\mathcal B}
\newcommand{\DD}{\mathcal D}
\newcommand{\UU}{\mathcal U}
\newcommand{\VV}{\mathcal V}
\newcommand{\TT}{\mathcal T}
\newcommand{\FFm}{\mathcal F}
\newcommand{\dP}{\mathrm{dP}}
\newcommand{\pdp}{\mathrm{PdP}}
\newcommand{\DT}{\mathrm{DT}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\RHom}{RHom}

\definecolor{cutink}{RGB}{23,79,100}
\tikzset{
  qvertex/.style={circle,draw=black,fill=white,line width=.5pt,
    font=\small,minimum size=5.4mm,inner sep=.3pt},
  qarrow/.style={draw=black,line width=.5pt,
    -{Stealth[length=1.9mm,width=1.5mm]},shorten <=.6pt,shorten >=.6pt},
  qcut/.style={qarrow,draw=cutink,line width=.71pt,dash pattern=on 2.55pt off 1.35pt},
  qover/.style={preaction={draw=white,solid,arrows=-,line width=2.8pt}},
  qlabel/.style={font=\small,fill=white,inner sep=.7pt},
  qsurface/.style={font=\normalsize,inner sep=0pt}
}
\newcommand{\qvertex}[3]{\node[qvertex] (v#1) at (#2,#3) {$#1$};}
\newcommand{\qname}[1]{\ensuremath{\mathtt{#1}}}
\newcommand{\qedge}[6]{%
  \draw[#1] (v#2) to[#5] node[qlabel,#6] {\qname{#4}} (v#3);}
\newcommand{\qouter}[7]{%
  \draw[#1] (v#2) .. controls #5 and #6 .. node[qlabel,#7] {\qname{#4}} (v#3);}

\title{From quiver attractors to sheaf DT invariants\\on local toric del Pezzo surfaces}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let~$S$ be a smooth complex toric del Pezzo surface. We compute rational refined Donaldson--Thomas invariants and their numerical limits for compactly supported sheaves of positive pushforward rank on~$\Tot(K_S)$, with anticanonical Gieseker stability and the cotangent orientation. We identify the semistable sheaf series with a factor of the quiver series. The flow tree formula then recovers the sheaf invariants from quiver attractor invariants. We treat multiples of line bundle classes on~$\PP^2$ separately.
\end{abstract}

\section{The problem and the main results}\label{sec:intro}

Consider the ideal sheaf of a point on the projective plane. Pushed forward to the total space of the canonical bundle, it belongs to a moduli space isomorphic to the plane itself. Its numerical Donaldson--Thomas (DT) invariant is three. In the quiver coordinates of Proposition~\ref{prop:point} the ideal has dimension vector~$(1,1,0)$. Its unbarred attractor invariant (Definition~\ref{def:star}) vanishes~\cite[Theorem~1.1]{Xing}.

A single flow tree accounts for the difference. The simple representation at each occupied vertex contributes one. In the refinement variable~$y$, the three arrows between these vertices contribute
\begin{equation*}
 \frac{(-y)^3-(-y)^{-3}}{(-y)-(-y)^{-1}}=y^{-2}+1+y^2\,.
\end{equation*}
Setting~$y=1$ gives three. Which stability condition at the root of a flow tree counts sheaves on the threefold? When several classes have the same slope, how can we separate their walls without changing the answer?

We answer these questions for all five smooth toric del Pezzo surfaces. Theorem~\ref{thm:tree} expresses the sheaf invariant as a finite tree sum. Theorem~\ref{thm:comparison} identifies the corresponding semistable factor of the quiver series. Theorem~\ref{thm:all} gives the range of the formula and evaluates the exceptional classes. We count unframed sheaves, allowing strictly semistable objects.

\subsection{Sheaves and their two invariants}\label{sec:local}
We work over~$\CC$. Throughout the paper we list the five smooth toric del Pezzo surfaces~$S$ in the following order,
\begin{equation*}
 \PP^2,\quad \FF_0=\PP^1\times\PP^1,\quad
 \FF_1=\operatorname{Bl}_1\PP^2,\quad
 \dP_2=\operatorname{Bl}_2\PP^2,\quad \dP_3=\operatorname{Bl}_3\PP^2\,,
\end{equation*}
where the blow-ups are at distinct torus fixed points. We write~$K_S$ for the canonical divisor and its line bundle. Put~$H=-K_S$, let~$\pi:X=\Tot(K_S)\to S$ be the bundle projection and write~$i:S\hookrightarrow X$ for the zero section. For a divisor~$A$ put~$F(A)=F\otimes\OO_S(A)$. We use cohomological shifts, so~$H^j(F[k])=H^{j+k}(F)$.

Write~$K_{\rm num}(S)$ for the Grothendieck group of coherent sheaves modulo the radical of the Euler pairing~$\chi_S(F,G)=\sum_j(-1)^j\dim\Ext^j_S(F,G)$. A sheaf on~$S$ stands for its class in numerical expressions.

A coherent sheaf~$E$ on~$X$ with proper support has a coherent pushforward, since~$\pi$ is affine and proper on that support, hence finite there. We assign to~$E$ the class~$v=[\pi_*E]$. For any~$v\in K_{\rm num}(S)$ put
\begin{equation*}
 r(v)=\rk v,\qquad c(v)=c_1(v),\qquad e(v)=\chi(S,v),\qquad h(v)=H\cdot c(v)\,.
\end{equation*}
Here~$e$ is the Euler characteristic and~$h$ the degree. Rank, first Chern class and Euler characteristic determine~$v$ by Riemann--Roch. For~$r(v)>0$ set~$p(v)=(h(v)/r(v),e(v)/r(v))$. Its first coordinate is the slope. Lexicographic comparison of these pairs agrees with comparison of reduced Hilbert polynomials for large~$m$, since
\begin{equation*}
 \frac{\chi(S,v(mH))}{r(v)}=\frac{H^2}{2}(m^2+m)+\frac{h(v)}{r(v)}m+\frac{e(v)}{r(v)}\,.
\end{equation*}

\begin{definition}\label{def:gieseker}
Let~$E$ be a coherent sheaf of proper support and positive pushforward rank on~$X$. Purity means that every nonzero subsheaf has the same dimension as~$E$. We use the Hilbert polynomial of~$\pi_*E$ with respect to~$H$. The sheaf~$E$ is Gieseker semistable if it is pure of dimension two and every nonzero proper subsheaf~$F$ satisfies~$p([\pi_*F])\le p([\pi_*E])$. Stability means that all these inequalities are strict.
\end{definition}

Finiteness on the support preserves dimension, so every nonzero subsheaf in this test has positive pushforward rank. Write~$\MM_X(v)$ for the stack of these semistable sheaves of class~$v$ and~$\MM_S(v)$ for the stack of Gieseker semistable torsion-free sheaves of class~$v$ on~$S$. We use the description of~$\MM_X(v)$ by~$\MM_S(v)$ via~$i_*$, proved in Proposition~\ref{prop:local}.

\paragraph{Normalization.} For a complex variety~$Y$ write~$P(Y)$ for the compactly supported virtual Poincar\'e polynomial. With~$W_\bullet$ the weight filtration on compactly supported cohomology, our convention is~\cite[\S2.6, (2.33)--(2.35)]{MM}
\begin{equation*}
 P(Y)=\sum_{i,j\in\ZZ}(-1)^i y^j\dim\operatorname{Gr}^{W}_j H_c^i(Y,\mathbb Q)\,.
\end{equation*}
Thus~$P(\mathbb A^1)=q=y^2$ and~$P(Y)=\sum_j(-y)^j b_j(Y)$ for smooth projective~$Y$ with Betti numbers~$b_j(Y)=\dim H^j(Y,\mathbb Q)$. For a quotient stack~$[Y/G]$ with~$G$ a product of general linear groups, set~$P([Y/G])=P(Y)/P(G)$ as in~\cite[\S2.5]{MP}. Automorphisms can thus introduce poles. Set
\begin{equation}\label{eq:normal}
 t=-y,\qquad s=s(y)=y^{-1}-y=t-t^{-1},\qquad
 I_X(v)=t^{\chi_S(v,v)}P(\MM_S(v))\,.
\end{equation}

Write~$\mathbb L$ for the class of the affine line, with~$\mathbb L^{1/2}$ realized as~$t$. On the $(-1)$-shifted cotangent stack of a derived stack~$Y$ we use the standard orientation for the critical locus of the zero function. Its square root is the pullback of the determinant of the cotangent complex of~$Y$. The square isomorphism includes the sign~$(-1)^{\mathrm{vdim}\,Y}$, where~$\mathrm{vdim}$ denotes virtual dimension~\cite[\S\S6.1.3--6.1.4]{Sym}. Section~\ref{sec:normalization} explains why this gives the power of~$t$ in~\eqref{eq:normal} and how to take the numerical limit.

\paragraph{Two logarithms.} For a series~$F$ over~$\mathbb Q(y)$ we write~$[z^v]F$ for the coefficient of the formal monomial~$z^v$. The monomials satisfy~$z^u z^v=z^{u+v}$. On series with constant term one we use the ordinary logarithm~$\log$ and the plethystic logarithm~$\Log$. The latter inverts the map on series~$f$ with zero constant term
\begin{equation*}
 \Exp(f)=\exp\left(\sum_{k\ge1}\frac{f(y^k,z^k)}{k}\right),\qquad (z^k)^v=z^{kv}\,.
\end{equation*}

In particular this substitution sends~$t$ to~$-y^k$. We complete in positive rank, so a coefficient of rank~$r$ uses only terms of rank at most~$r$. At fixed reduced polynomial only finitely many nonempty classes occur in bounded rank, by Lemma~\ref{lem:finite} in Section~\ref{sec:normalization}.

\begin{definition}\label{def:sheaf}
Fix~$v\in K_{\rm num}(S)$ of positive rank, and put~$p=p(v)$. The stack series at~$p$, the rational refined Donaldson--Thomas (DT) invariant and the refined Bogomolny--Prasad--Sommerfield (BPS) invariant are given by
\begin{equation}\label{eq:sheaf}
 \begin{aligned}
 I_p&=1+\sum_{\substack{u\in K_{\rm num}(S)\\ r(u)>0,\ p(u)=p}} I_X(u)z^u\,,\\
 \overline\Omega_X(v;y)&=s[z^v]\log I_p\,,\qquad
 \Omega_X(v;y)=s[z^v]\Log I_p\,.
 \end{aligned}
\end{equation}
The generalized numerical DT invariant~$\overline{\DT}_X(v)$ and the BPS index~$\Omega_X(v;1)$ are the respective limits at~$y=1$.
\end{definition}

Taking the ordinary logarithm of~$\Exp(\Log I_p)$ gives the multiple-cover formula
\begin{equation}\label{eq:cover}
 \overline\Omega_X(v;y)=\sum_{\substack{k\ge1\\v=ku}}\frac{s(y)}{k\,s(y^k)}\Omega_X(u;y^k)\,.
\end{equation}

The sum runs over positive integers~$k$ dividing~$v$ in the numerical lattice, with~$u=v/k$. In particular the two refinements agree at a primitive class. The normalization of~$I_X$ and the unbarred invariant is that of Manschot and Mozgovoy~\cite[(4.2)--(4.7), Remark~4.3]{MM}. Our barred coefficient is~$s(y)$ times their coefficient in~\cite[(4.4)]{MM}. We impose no genericity assumption on~$H$. Riemann--Roch gives~\cite[(2.3), Remark~3.6]{MM}
\begin{equation}\label{eq:skew}
 \chi_S(u,v)-\chi_S(v,u)=r(u)h(v)-r(v)h(u)\,,
\end{equation}
so the skew form vanishes on classes of equal slope. This accounts for the commutative product in~\eqref{eq:sheaf}. Proposition~\ref{prop:numeric} identifies the limits with the numerical convention of~\cite[Definitions~5.15 and~6.10, (6.14)--(6.15)]{JS} using the local stack construction in~\cite[(4.2.6.1)]{Bu}.

\subsection{The root of a tree}\label{sec:trees}
Each choice of a line bundle gives coordinates on the numerical lattice. To use the quiver we need coordinates in which the sheaves are represented by modules. We specify a sufficient interval for this to hold.

Take the quiver~$Q$ with potential~$W$ (a linear combination of cyclic paths) of Xing~\cite[\S\S3--7]{Xing} for~$S$, with vertices~$Q_0=\{1,\dots,N\}$ and arrows~$Q_1$. We call a vector in~$\ZZ^{Q_0}$ a charge and compare such vectors coordinatewise. Denote the standard basis of~$\ZZ^{Q_0}$ by~$e_i$. For vectors~$a,b$ in this lattice, set
\begin{equation*}
 \chi_Q(a,b)=\sum_i a_i b_i-\sum_{i\to j}a_i b_j,\qquad
 \langle a,b\rangle=\chi_Q(a,b)-\chi_Q(b,a)\,.
\end{equation*}
Put~$B(a,b)=-\langle a,b\rangle$. Thus~$B(e_i,e_j)$ is the number of arrows~$i\to j$ minus the number~$j\to i$, with multiplicities. Once the attractor invariants are known, the tree calculation needs only~$B$ and the charge at the root.

Number the toric boundary curves~$D_1,\ldots,D_N$ cyclically, with indices modulo~$N$ represented by~$1,\ldots,N$. In the surface order of Section~\ref{sec:local}, choose the numbering so that the lists~$(D_i^2)_{i=1}^N$ are
\begin{equation*}
 (1,1,1),\quad (0,0,0,0),\quad (-1,0,1,0),\quad
 (0,0,-1,-1,-1),\quad (-1,-1,-1,-1,-1,-1)\,.
\end{equation*}
A blow-up inserts a curve of square~$-1$ and lowers the squares of its two neighbours by one. Write~$o=(o_1,\ldots,o_N)$ for the cyclic order starting at vertex~$1$, except that we start at~$4$ on~$\FF_1$ and at~$3$ on~$\dP_2$. Thus the latter two orders are~$(4,1,2,3)$ and~$(3,4,5,1,2)$. Figure~\ref{fig:quivers} keeps the original vertex numbers. In particular, the label~$j$ at position~$k$ means~$j=o_k$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \begin{scope}[xshift=-5.22cm]
    \qvertex{1}{0}{1.27}
    \qvertex{2}{1.67}{-.94}
    \qvertex{3}{-1.67}{-.94}
    \qedge{qarrow}{1}{2}{a}{bend left=27}{midway}
    \qedge{qarrow}{1}{2}{b}{}{midway}
    \qedge{qarrow}{1}{2}{c}{bend right=27}{midway}
    \qedge{qarrow}{2}{3}{d}{bend left=21}{midway}
    \qedge{qarrow}{2}{3}{e}{}{midway}
    \qedge{qarrow}{2}{3}{f}{bend right=21}{midway}
    \qedge{qcut}{3}{1}{g}{bend left=27}{midway}
    \qedge{qcut}{3}{1}{h}{}{midway}
    \qedge{qcut}{3}{1}{i}{bend right=27}{midway}
    \node[qsurface] at (0,-1.99) {$\PP^2$};
  \end{scope}
  \begin{scope}
    \qvertex{1}{-1.57}{1.04}
    \qvertex{2}{1.57}{1.04}
    \qvertex{3}{1.57}{-1.04}
    \qvertex{4}{-1.57}{-1.04}
    \qedge{qarrow}{1}{2}{a}{bend left=12}{midway}
    \qedge{qarrow}{1}{2}{b}{bend right=12}{midway}
    \qedge{qarrow}{2}{3}{c}{bend left=20}{midway}
    \qedge{qarrow}{2}{3}{d}{bend right=20}{midway}
    \qedge{qarrow}{3}{4}{e}{bend left=12}{midway}
    \qedge{qarrow}{3}{4}{f}{bend right=12}{midway}
    \qedge{qcut}{4}{1}{g}{bend left=20}{midway}
    \qedge{qcut}{4}{1}{h}{bend right=20}{midway}
    \node[qsurface] at (0,-1.99) {$\FF_0$};
  \end{scope}
  \begin{scope}[xshift=5.22cm]
    \qvertex{4}{-1.57}{1.04}
    \qvertex{1}{1.57}{1.04}
    \qvertex{2}{1.57}{-1.04}
    \qvertex{3}{-1.57}{-1.04}
    \qedge{qarrow}{1}{2}{a}{}{midway}
    \qedge{qarrow}{1}{3}{b}{}{pos=.29}
    \qedge{qarrow}{2}{3}{c}{bend left=12}{midway}
    \qedge{qarrow}{2}{3}{d}{bend right=12}{midway}
    \qedge{qcut}{3}{4}{e}{bend left=33}{midway}
    \qedge{qcut}{3}{4}{f}{}{midway}
    \qedge{qcut}{3}{4}{g}{bend right=33}{midway}
    \qedge{qarrow}{4}{1}{h}{bend left=12}{midway}
    \qedge{qarrow}{4}{1}{i}{bend right=12}{midway}
    \qedge{qarrow,qover}{4}{2}{j}{}{pos=.29}
    \node[qsurface] at (0,-1.99) {$\FF_1$};
  \end{scope}
  \begin{scope}[xshift=-3.76cm,yshift=-4.54cm]
    \qvertex{3}{-1.91}{.51}
    \qvertex{4}{0}{1.41}
    \qvertex{5}{1.91}{.51}
    \qvertex{1}{1.18}{-1.25}
    \qvertex{2}{-1.18}{-1.25}
    \qedge{qarrow}{1}{2}{a}{bend left=17}{midway}
    \qedge{qarrow}{1}{2}{b}{bend right=14}{midway}
    \qedge{qcut}{2}{3}{c}{bend left=20}{midway}
    \qedge{qcut}{2}{3}{d}{bend right=20}{midway}
    \qedge{qarrow}{3}{4}{e}{}{midway}
    \qedge{qarrow}{3}{5}{f}{}{midway}
    \qouter{qarrow}{4}{1}{g}{(3.24,2.19)}{(3.71,-1.52)}{pos=.48}
    \qedge{qarrow}{4}{5}{h}{}{midway}
    \qedge{qarrow}{5}{1}{i}{}{midway}
    \qedge{qarrow}{5}{2}{j}{bend right=9}{midway}
    \qouter{qcut}{2}{4}{k}{(-3.71,-1.52)}{(-3.24,2.19)}{pos=.52}
    \node[qsurface] at (0,-2.83) {$\dP_2$};
  \end{scope}
  \begin{scope}[xshift=3.76cm,yshift=-4.54cm]
    \qvertex{1}{-1.90}{.66}
    \qvertex{2}{0}{1.41}
    \qvertex{3}{1.90}{.66}
    \qvertex{4}{1.90}{-.66}
    \qvertex{5}{0}{-1.41}
    \qvertex{6}{-1.90}{-.66}
    \qedge{qarrow}{1}{2}{a}{}{midway}
    \qedge{qarrow}{2}{3}{b}{}{midway}
    \qedge{qarrow}{3}{4}{c}{}{midway}
    \qedge{qarrow}{4}{5}{d}{}{midway}
    \qedge{qarrow}{5}{6}{e}{}{midway}
    \qedge{qcut}{6}{1}{f}{}{midway}
    \qedge{qarrow}{1}{3}{g}{}{midway}
    \qouter{qarrow}{2}{4}{h}{(2.58,2.25)}{(3.68,.28)}{pos=.53}
    \qedge{qarrow}{3}{5}{i}{}{midway}
    \qouter{qarrow}{4}{6}{j}{(1.62,-2.46)}{(-1.62,-2.46)}{midway}
    \qedge{qcut}{5}{1}{k}{}{midway}
    \qouter{qcut}{6}{2}{l}{(-3.68,.28)}{(-2.58,2.25)}{pos=.47}
    \node[qsurface] at (0,-2.83) {$\dP_3$};
  \end{scope}
\end{tikzpicture}
\caption{The five quivers in the original vertex numbering. Read clockwise from~$o_1$. The dashed arrows point backwards in this order. Deleting them gives the acyclic quivers of Section~\ref{sec:cut}. Arrow letters follow~\cite[Figures~1--5]{Xing}.}
\label{fig:quivers}
\end{figure}

\begin{definition}\label{def:window}
For a line bundle~$L$ on~$S$, define the divisors~$B_i$, line bundles~$T_i$ and charge map~$d=d_L:K_{\rm num}(S)\to\ZZ^{Q_0}$ by
\begin{equation}\label{eq:bundles}
 B_{o_j}=\sum_{1\le k<j}D_{o_k},\qquad T_i=L(-B_i),\qquad d_i(v)=-\chi_S(T_i,v)\,.
\end{equation}

Here~$B_{o_1}=0$ and~$d_i$ is the component at vertex~$i$. The \emph{window} for~$L$ consists of the classes~$v$ of positive rank satisfying the strict lexicographic inequalities
\begin{equation}\label{eq:window}
 \max_i p(T_i(K_S)) < p(v) < \min_i p(T_i)\,.
\end{equation}
\end{definition}

The homomorphism~$d_L$ is an integral isomorphism. Indeed, the line bundles in reverse order form a full strong exceptional collection by Proposition~\ref{prop:cut}. Their Euler matrix is unitriangular. The minus sign in~\eqref{eq:bundles} comes from a shift by one in~\eqref{eq:charge}. With~$A_i=c_1(T_i)$, Riemann--Roch gives
\begin{equation}\label{eq:rr}
 d_i(v)=-e(v)+c(v)\cdot A_i+\frac{r(v)}2(H\cdot A_i-A_i^2)\,.
\end{equation}

The two arrows~$\mathtt h,\mathtt i$ in Figure~\ref{fig:quivers} give~$B(e_4,e_1)=2$ on~$\FF_1$. Section~\ref{sec:cut} relates this order to the line bundles. The two strict bounds in~\eqref{eq:window} kill the degree-zero and degree-two terms of the derived Hom from~$T_i$ to a semistable sheaf. Section~\ref{sec:hearts} uses the same bounds to test submodules.

\subsection{The flow tree formula}
Fix a positive-rank class~$v$ in the window and suppose that~$D=d(v)\ge0$. The weight at the root is the negative of the self-stability weight~$B(D,-)$. A split contributes a quantum integer and a leaf of charge~$ke_i$ contributes the multiple-cover factor in~\eqref{eq:cover}. For integers~$m,k\ge1$ put
\begin{equation}\label{eq:flowdata}
 \theta=-B(D,-),\qquad [m]_t=\frac{t^m-t^{-m}}{t-t^{-1}},\qquad
 l_k(y)=\frac{s(y)}{k\,s(y^k)}\,.
\end{equation}

Section~\ref{sec:reconstruct} explains why only multiples of vertex charges occur as leaves. At each vertex~$i$ we must therefore partition~$d_i(v)$.

Let~$\Pi(D)$ be the set of arrays~$n=(n_{ik})_{1\le i\le N,\,k\ge1}$ of nonnegative integers satisfying~$\sum_{k\ge1} k n_{ik}=d_i(v)$ for every~$i$. A zero coordinate has the empty partition. Form the list~$\gamma(n)$ by taking~$n_{ik}$ copies of~$ke_i$ in any fixed order. Its length is~$b=\sum_{i,k}n_{ik}$. Copies of the same charge have distinct labels.

\goodbreak
\begin{definition}\label{def:trees}
Let~$\gamma=(\gamma_1,\ldots,\gamma_b)$ be an ordered list of nonzero vectors in~$\ZZ_{\ge0}^{Q_0}$ with sum~$D$. Consider rooted binary trees with leaves labelled by~$1,\ldots,b$ and unordered children. Identify a node with the set~$P$ of its descendant labels, so the root is~$P_{\rm root}=\{1,\ldots,b\}$. For~$U\subseteq P$ and a weight vector~$\lambda\in\mathbb R^P$ of sum zero, write
\begin{equation*}
 a_U=\sum_{j\in U}\gamma_j,\qquad \lambda(U)=\sum_{j\in U}\lambda_j,\qquad
 B(U,V)=B(a_U,a_V)\quad(V\subseteq P)\,.
\end{equation*}
At the root take

\begin{equation}\label{eq:liftweight}
 \lambda_j=\theta(\gamma_j)+\epsilon^j-\frac1b\sum_{h=1}^b\epsilon^h,\qquad 0<\epsilon\ll1\,.
\end{equation}

We read the sign of a polynomial in~$\epsilon$ from its lowest nonzero coefficient. At a node~$P$ with weight~$\lambda$, a split~$P=U\sqcup V$ into nonempty subsets is admissible if
\begin{equation*}
 m\lambda(U)>0,\qquad m=B(U,V)\,.
\end{equation*}
Each admissible split contributes~$[|m|]_t$. We call the positive ratio~$\lambda(U)/m$ its \emph{crossing time}. Its children receive the restrictions of the weight
\begin{equation}\label{eq:flowstep}
 \lambda'_j=\lambda_j+\frac{\lambda(U)}{m}B(a_P,\gamma_j)\qquad(j\in P)\,.
\end{equation}

Define~$T(\gamma)$ by summing the product of the split factors over all trees whose splits are admissible. A single leaf contributes one. If no tree is admissible, the sum is zero.
\end{definition}

Indeed~$B(P,U)=-m$ and~$B(P,V)=m$, so~$\lambda'(U)=\lambda'(V)=0$. Exchanging the children negates both~$m$ and~$\lambda(U)$ and preserves the test, crossing time and update.

At the root~$\theta(a_U)=m$, so every split with~$m\ne0$ passes. Each such split has crossing time with constant term one. The sum includes all these crossings, even when their times differ. Since~$\theta(\gamma_j)=-B(D,\gamma_j)$, the update cancels the constant term of every label weight. Higher powers of~$\epsilon$ decide which of two equally charged leaves joins a third in Example~\ref{ex:split}. A perturbation is \emph{generic} if no proper nonempty subset has weight zero and distinct unordered splits with nonzero pairing have distinct ratios~$\lambda(U)/m$. We require these conditions after every sequence of updates with nonzero pairing. Lemma~\ref{lem:flowgeneric} verifies them for~\eqref{eq:liftweight}.

Write~$\mu_{\rm ar}$ for the arithmetic M\"obius function. In a sum over~$k\mid v$, the divisor~$k$ is positive and~$v/k$ belongs to~$K_{\rm num}(S)$.
\begin{mainthm}\label{thm:tree}
Let~$S$ be a smooth complex toric del Pezzo surface in Section~\ref{sec:local}, $H=-K_S$ and~${X=\Tot(K_S)}$. Let~$v\in K_{\rm num}(S)$ have positive rank and let~$L\in\operatorname{Pic}(S)$ satisfy~\eqref{eq:window} with~${D=d_L(v)\ge0}$. For compactly supported, unframed~$H$-Gieseker semistable sheaves on~$X$ of pushforward class~$v$, take the cotangent orientation and the invariants of Definition~\ref{def:sheaf}. For the tree sum of Definition~\ref{def:trees} with initial weight~$-B(D,-)$ one has
\begin{align}
 \overline\Omega_X(v;y)
 &=\sum_{n\in\Pi(D)} T(\gamma(n))
                 \prod_{i,k}\frac{l_k(y)^{n_{ik}}}{n_{ik}!}\,,\label{eq:trees}\\
 \Omega_X(v;y)
 &=\sum_{k\mid v}\mu_{\rm ar}(k)\,l_k(y)\,\overline\Omega_X(v/k;y^k)\,.\label{eq:mob}
\end{align}

The product in~\eqref{eq:trees} ranges over~$1\le i\le N$ and~$1\le k\le d_i(v)$. Each tree sum is independent of the ordering of the list and of the sufficiently small generic perturbation. The numerical count~$\overline{\DT}_X(v)$ is obtained in~\eqref{eq:trees} by replacing~$l_k(y)$ by~$1/k^2$ and~$[m]_t$ by~$(-1)^{m-1}m$ for~$m>0$.
\end{mainthm}

The proof is in Section~\ref{sec:treeproof}. Each term of the inversion uses the same~$L$ with root~$D/k$, since~$p(v/k)=p(v)$. The factorials count permutations of leaves with identical charge. One must include these denominators only once, after computing the labelled tree sum.

\subsection{The semistable factor}
The tree starts with the slope term of the Gieseker comparison. To connect it with sheaves we first keep both coefficients. Write~$p=(\mu,\nu)$ for a pair in the interval~\eqref{eq:window} and equip~$\mathbb R^2$ with the lexicographic order. Write~$d=d_L$. Define the weights~$w=(w_1,w_2)$ on~$K_{\rm num}(S)$ and~$\eta=(\eta_1,\eta_2)$ on~$\ZZ^{Q_0}$ by
\begin{equation}\label{eq:w}
 w(v)=\big(h(v)-\mu r(v),\,e(v)-\nu r(v)\big),\qquad \eta=w\circ d^{-1}\,.
\end{equation}
For~$p=p(v)$, equation~\eqref{eq:opposite} gives~$\theta=r(v)\eta_1$. Thus the root weight tests slopes, while~$\eta_2$ resolves slope ties.

Use finite-dimensional representations, with arrows acting from source to target. In the path algebra~$\CC Q$ multiplication is composition, so these are left modules. We name paths in traversal order. If~$\mathtt a:i\to j$ and~$\mathtt b:j\to k$, the word~$\mathtt{ab}$ denotes the composite~$\mathtt b\circ\mathtt a$. For an additive weight with real or lexicographically ordered values we test semistability only on objects of weight zero. Each submodule must have nonpositive weight. For stability every nonzero proper submodule must have negative weight.

Write~$J=\CC Q/(\partial_a W)_{a\in Q_1}$ for the ordinary Jacobian algebra. The cyclic derivative removes the indicated arrow and reads the remaining path from its head, summing over occurrences. The set~$I$ of dashed arrows in Figure~\ref{fig:quivers} is a cut, so each cyclic monomial of~$W$ contains exactly one arrow in~$I$. Table~\ref{tab:cut} gives the relations obtained by differentiating at the cut arrows. Set
\begin{equation*}
 Q'=Q\setminus I,\qquad R=\CC Q'/(\partial_aW\mid a\in I)\,.
\end{equation*}
An~$R$-module gives a~$J$-module by setting all cut arrows to zero. We call this its \emph{zero-cut lift}.

To keep track of the potential we use the completed quantum torus of Mozgovoy and Pioline~\cite[\S\S2.5--2.6, 3.1--3.6]{MP}. Its elements are series over~$\mathbb Q(y)$ in nonnegative degrees~$a\in\ZZ^{Q_0}$, with product
\begin{equation}\label{eq:qt}
 x^a\circ x^b=t^{\langle a,b\rangle}x^{a+b}\,.
\end{equation}

For a dimension vector~$a\ge0$ put
\begin{equation*}
 \operatorname{Rep}(Q,a)=\prod_{i\to j}\Hom_\CC(\CC^{a_i},\CC^{a_j}),
 \qquad G_a=\prod_i\GL_{a_i}(\CC)\,.
\end{equation*}
The first space contains all arrow matrices, before imposing relations. The second group acts by changes of basis. Evaluating~$W$ and taking traces gives a function~$f_a:\operatorname{Rep}(Q,a)\to\CC$. In the presence of a cut the total unframed DT stack series at trivial stability is~\cite[Remark~2.6, (2.40)--(2.41)]{MP}
\begin{equation}\label{eq:quiverstack}
 A=\sum_{a\ge0} A_a x^a,\qquad
 A_a=t^{\chi_Q(a,a)}
 \frac{P(f_a^{-1}(0))-P(f_a^{-1}(1))}{P(G_a)}\,.
\end{equation}
The fiber difference retains the potential weight. The ordinary class of the Jacobian representation variety alone would omit it. We verify the cut expression for~$A_a$ in~\eqref{eq:total}.

A change of stability extracts a factor of this series. For any additive weight~$\eta$ and any series~$F$ with constant term one, define~$\mathcal P_\eta(F)$ by the unique factorization
\begin{equation}\label{eq:3}
 F=F_+\circ F_0\circ F_-,\qquad \mathcal P_\eta(F)=F_0\,,
\end{equation}
where the factors have constant term one and their remaining terms have positive, zero and negative weights, respectively. To obtain them recursively, work in increasing height~$|a|=\sum_i a_i$. From~$[x^a]F$ subtract all products involving at least two nonconstant terms. Their degrees have smaller height. Exactly one factor receives the remainder, according to the sign of~$\eta(a)$. This proves existence and uniqueness and uses only the signs on the integer box~$[0,a]=\{u\in\ZZ^{Q_0}:0\le u_i\le a_i\}$.

The wall-crossing theorem~\cite[Theorem~3.1, (3.20)--(3.26)]{MP} identifies~$A_\eta=\mathcal P_\eta(A)$ with the semistable stack series of weight zero. The order in~\eqref{eq:3} agrees with descending slope~$\eta(a)/|a|$, with the subobject first. For lexicographically ordered pairs of weights we may choose~$\eta_1+\epsilon\eta_2$ on each finite box with~$\epsilon>0$ so small that every strict sign and every zero is preserved.

The next statement identifies a whole factor before taking either logarithm. This distinction matters when two nonproportional classes have the same reduced Hilbert polynomial.

\begin{mainthm}\label{thm:comparison}
Let~$S$ be a surface of Section~\ref{sec:local} with~$H=-K_S$ and~$X=\Tot(K_S)$. Fix a line bundle~$L$ and a pair~$p$ satisfying~\eqref{eq:window} in place of~$p(v)$. Take the weight~$\eta$ of~\eqref{eq:w} and the cut~$I$ above. The~$\eta$-semistable~$J$-modules of weight zero are precisely the zero-cut lifts of the~$\eta$-semistable~$R$-modules of weight zero. For each~$d(v)\ge0$ with~$d(v)\ne0$, the stack of these modules in dimension~$d(v)$ is isomorphic to~$\MM_X(v)$ if~$r(v)>0$ and~$p(v)=p$, and is empty otherwise. The identification preserves stability.

For the cotangent orientation and the series~\eqref{eq:quiverstack} one has
\begin{equation}\label{eq:answer}
 \mathcal P_\eta(A)=1+\sum_{r(v)>0,\ p(v)=p,\ d(v)\ge0} I_X(v)x^{d(v)}\,.
\end{equation}
Every positive-rank class~$v$ with~$p(v)=p$ and~$\MM_X(v)\ne\varnothing$ satisfies~$d(v)\ge0$ componentwise. The quantum torus product is commutative on the support of this factor.
\end{mainthm}

Section~\ref{sec:comparison} proves Theorem~\ref{thm:comparison}. In particular, categories of semistable objects enter twice. First one compares the objects, including families. Then one computes the weight with which their stack occurs in the potential series.

\begin{example}\label{ex:tie}
On~$\FF_0$ we write~$\OO(a,b)$ in the basis of the two pullbacks of~$\OO_{\PP^1}(1)$. The line bundles~$\OO(1,0)$ and~$\OO(0,1)$ have the same pair~$p=(2,2)$. Their classes~$a,b$ are distinct and~$v=a+b$ is primitive, since~$c(v)=(1,1)$. The direct sum is strictly semistable. In the ordinary logarithm the two orders of~$a,b$ contribute
\begin{equation*}
 -\tfrac12\big(I_X(a)I_X(b)+I_X(b)I_X(a)\big)=-I_X(a)I_X(b)\,.
\end{equation*}
A logarithm taken only on the ray of~$v$ would miss this term. The divisor correction in~\eqref{eq:cover} has only the term~$k=1$ and cannot supply it.
\end{example}

\subsection{Coverage in positive rank}
The same quiver suffices as~$p$ varies. We change the collection by varying~$L$ and keep the polarization fixed. The width of the interval in slope is~$H\cdot D_{o_N}$, at least the positive generator~$g$ of~$H\cdot\operatorname{Pic}(S)$. At an endpoint the Euler characteristic determines membership.

\begin{mainthm}\label{thm:all}
Let~$S$ be a surface of Section~\ref{sec:local}, $H=-K_S$, $X=\Tot(K_S)$ and~$v\in K_{\rm num}(S)$ of rank~$r>0$. Use the invariants of Definition~\ref{def:sheaf}. A line bundle~$L$ satisfying~\eqref{eq:window} exists except precisely when~$S=\PP^2$ and~$v=r[\OO(a)]$ for some~$a\in\ZZ$.

For any such window use~$d=d_L$ and~$\eta$ of~\eqref{eq:w} at~$p=p(v)$. If some coordinate of~$d(v)$ is negative, then~$\MM_X(v)$ is empty and both refined invariants vanish. Otherwise
\begin{equation}\label{eq:algorithm}
 \Omega_X(v;y)=s[x^{d(v)}]\Log\mathcal P_\eta(A),\qquad
 \overline{\DT}_X(v)=\lim_{y\to1}s[x^{d(v)}]\log\mathcal P_\eta(A)\,.
\end{equation}
Write~$\mathbf1_{r=1}$ for the indicator of~$r=1$. For the exceptional plane classes~$r[\OO(a)]$ one has~$\Omega_X(v;y)=\mathbf1_{r=1}$, $\overline\Omega_X(v;y)=l_r(y)$ and~$\overline{\DT}_X(v)=1/r^2$.
\end{mainthm}

The proof in Section~\ref{sec:window} constructs~$L$ and evaluates the exceptional classes directly. Thus Theorem~\ref{thm:tree} can be applied with any admissible choice of coordinates. The sum of the trees is independent of that choice because it computes the same sheaf invariant.

\goodbreak
\subsection{Earlier results and the proof}

\paragraph{The counting problem.}
Beaujard, Manschot and Pioline~\cite[(2.57)--(2.63), \S\S3--6]{BMP} used exceptional collections and attractor flow trees to compute Vafa--Witten indices. Their canonical-chamber tables contain the seven unbarred answers that we recompute in Section~\ref{sec:examples}. On the plane, Toda~\cite[Theorem~1.1]{Toda} obtained numerical generating series in every positive rank. Bousseau~\cite[Theorems~0.1 and~0.2, \S\S6.1 and~6.3]{Bou} computed intersection Hodge numbers by scattering and described trees starting from line bundles. We ask how to compute the local DT weight from a fixed finite quiver, including at classes with strictly semistable objects. We compare series over~$\mathbb Q(y)$ after virtual Poincar\'e realization. This equality does not identify mixed Hodge structures or vanishing cycle complexes.

\paragraph{The chamber.}
Write~$r$ for the rank and, on the plane, $f$ for the degree against a line. Bousseau, Descombes, Le Floch and Pioline~\cite[\S6.4.4, p.~60]{BDLP} identify the anti-attractor and Gieseker indices in the intervals~$k-1\le f/r\le k$ for the collections indexed by~$k\in\ZZ$. Arg\"uz and Bousseau~\cite[(4.3), Theorem~4.1]{ABQ} use the rational numerical comparison for~$-1<f/r\le0$ to relate plane counts to punctured Gromov--Witten invariants. For~$\FF_0$, Le Floch, Pioline and Raj~\cite[(3.12), pp.~26--28]{LPR} discuss the corresponding equality for first Chern class of bidegree~$(a,b)$ with~$-r\le a+b\le0$. Their polarization~$H/2$ gives the same polynomial order. Theorem~\ref{thm:comparison} treats all five surfaces at the level of the full weighted factor. This requires keeping the second coordinate of the reduced polynomial even when the final tree formula uses only the first.

\paragraph{The weight.}
Maiorana~\cite[Definition~4.1, Theorem~4.14, Corollary~4.15]{Mai} compares sheaves and representations of a quiver with relations for monad-friendly collections in the region given by~\cite[(4.5)--(4.6)]{Mai}. We use the same interval of reduced polynomials as in~\cite[(4.5)]{Mai}. A tilt at the prescribed polynomial in Section~\ref{sec:hearts} lets us test subobjects for the five cuts directly. After the deleted arrows are restored, the differential of the relations forces them to vanish on semistable modules. This argument works for families, including those over nonreduced bases.

For the plane cut, Mozgovoy~\cite[Remark~8.7, Theorem~8.8]{Surf} compares the factors on all rays under a bound on the global dimension of a stability condition. We use the same dimensional reduction at trivial stability. To obtain the single factor in~\eqref{eq:answer}, it suffices to integrate two successive extensions. Example~\ref{ex:phases} shows why a bound on the entire slicing would require an additional argument.

\paragraph{The wall at the root.}
The tree expansion is that of Arg\"uz and Bousseau~\cite[Theorems~4.24 and~5.6]{AB}, with the attractor data of Xing~\cite[Theorem~1.1]{Xing}. To apply the expansion we must account for a possibly nongeneric initial weight. Fix~$v$ as in Theorem~\ref{thm:tree} and set~$D=d(v)$. For any~$u\in K_{\rm num}(S)$, equation~\eqref{eq:opposite} gives
\begin{equation*}
 \theta(d(u))=r(v)h(u)-h(v)r(u)=B(d(u),D-d(u))\,.
\end{equation*}
Thus two complementary charges tied in slope have zero pairing. This is the reason that refining the slope test can change the stack but leaves the target coefficient of its logarithm unchanged. The argument is related to the projection at self-stability in~\cite[Remark~3.3, Theorem~3.4]{Moz}. Section~\ref{sec:treeproof} proves the assertion with individual labels on repeated charges and derives the symmetry factors in~\eqref{eq:trees}. Section~\ref{sec:lower} explains which parts of this reasoning survive for points and curves.

\section{Computing the tree sum}\label{sec:examples}
Theorem~\ref{thm:tree} separates the calculation into a choice of leaves and a sum over their splittings. We first derive the leaf weights from the attractor spectrum. We then compute the splittings by conditioning on the two children of the root.

\subsection{From attractor invariants to leaves}\label{sec:reconstruct}
The subscript on an invariant specifies the stability condition. The subscript~$X$ refers to Gieseker stability on the threefold. On the quiver side, a weight~$\eta$ selects the middle factor~$A_\eta=\mathcal P_\eta(A)$ of~\eqref{eq:3}. We first take~$\eta:\ZZ^{Q_0}\to\mathbb R$.

\goodbreak
\begin{definition}\label{def:eta}
Let~$a\in\ZZ_{\ge0}^{Q_0}$ be a nonzero dimension vector with~${\eta(a)=0}$. Suppose~$\ker\eta\subseteq\ZZ^{Q_0}$ has rank one. All nonzero degrees of~$A_\eta$ then lie on one ray and its product is commutative. The unframed stack coefficient, rational refined DT invariant and refined DT invariant in the integer normalization are respectively~\cite[(3.12)--(3.13)]{MP}
\begin{equation}\label{eq:weightinv}
 A_\eta(a;y)=[x^a]A_\eta,\qquad
 \overline\Omega_\eta(a;y)=s[x^a]\log A_\eta,\qquad
 \Omega_\eta(a;y)=s[x^a]\Log A_\eta\,.
\end{equation}
\end{definition}

The divisor formula~\eqref{eq:cover} holds with~$a$ in place of~$v$. A general weight need not have commutative middle factor. At the weight of Theorem~\ref{thm:comparison}, however, we may apply~\eqref{eq:weightinv} to the entire commutative factor, including nonproportional degrees.

Each leaf uses the stability attached to its own charge. With our submodule inequality the self-stability weight of~$a$ is~$\langle -,a\rangle=B(a,-)$.

\begin{definition}\label{def:star}
For~$0\ne a\in\ZZ_{\ge0}^{Q_0}$ choose a real weight~$\eta_a$ vanishing on~$a$ whose integral kernel is contained in~$\mathbb Q a$ and which preserves each strict sign of~$B(a,-)$ on~$[0,a]$. The attractor values are
\begin{equation}\label{eq:star}
 A_*(a;y)=A_{\eta_a}(a;y),\quad
 \overline\Omega_*(a;y)=\overline\Omega_{\eta_a}(a;y),\quad
 \Omega_*(a;y)=\Omega_{\eta_a}(a;y)\,.
\end{equation}
\end{definition}

Such a perturbation exists because only finitely many strict signs must be preserved, and the other integral zeros are excluded by avoiding countably many proper hyperplanes in~$a^\perp=\{\eta:\eta(a)=0\}$. For a calculation in degree~$a$ one needs to avoid only the extra zeros in~$[0,a]$. Independence of the choice follows from~\cite[\S3.6, Theorem~3.7]{MP}. With the nonpositive submodule convention, the unbarred invariant agrees with~\cite[\S1, (1), \S8, (16)]{Xing}.

Write~$\delta=(1,\ldots,1)$ and~$b_2(S)=\dim H^2(S,\mathbb Q)$. For the five quivers with potential, Xing~\cite[Theorem~1.1]{Xing} gives
\begin{equation}\label{eq:attract}
 \Omega_*(a;y)=
 \begin{cases}
 1& a=e_i,\\
 -y^3-b_2(S)y-y^{-1}& a=n\delta,\ n\ge1,\\
 0&\text{otherwise.}
 \end{cases}
\end{equation}

For the plane see also~\cite[Theorem~1, (1.9), \S5.2]{BDLP}. For the quadric see~\cite[(1.4), footnote~6]{LPR} and the account in~\cite[p.~2]{Xing}. We use~\cite[Theorem~1.1]{Xing} in all five cases.

For any~$a\in\ZZ_{\ge0}^{Q_0}\setminus\{0\}$ one choice of~$\eta_a$ works simultaneously for each~$a/k$ with~$k\mid a$, meaning that~$k$ is a positive integer dividing every component. The strict signs agree by positive scaling and~$[0,a/k]\subseteq[0,a]$. Applying~\eqref{eq:cover} on this ray, with~$l_k(y)=s(y)/(k\,s(y^k))$, gives
\begin{equation}\label{eq:attractorray}
 \overline\Omega_*(a;y)=\sum_{k\mid a}l_k(y)\,\Omega_*(a/k;y^k)\,.
\end{equation}

At~$a=ke_i$, only the term indexed by~$k$ survives. Thus the leaf factor in~\eqref{eq:flowdata} is~$\overline\Omega_*(ke_i;y)=l_k(y)$. For example, at~$2e_i$ the unbarred value is zero and the rational value is~$1/(2(y+y^{-1}))$, with limit~$1/4$.

The only remaining candidates are multiples of~$\delta$. Every vertex in Figure~\ref{fig:quivers} has the same number of incoming and outgoing arrows. Hence~$B(\delta,-)=0$, so a diagonal leaf would have zero pairing at the split of its parent. Nor can it be the entire root, since~$d_L([\OO_x])=-\delta$ for any closed point~$x\in S$ by~\eqref{eq:bundles}. The isomorphism~$d_L$ would then assign rank zero to the root. This decoupling is the observation of~\cite[(2.57)--(2.63), footnote~14, \S6]{BMP}.

\subsection{Evaluating the tree sum}\label{sec:recurrence}
Fix the list~$\gamma$. For a nonempty set of labels~$P$ and a weight~$\lambda$ of sum zero on~$P$, let~$\tau(P,\lambda)$ be the tree sum starting at this node. For a singleton it is one. Otherwise, decompose a tree at its first split. With~$V=P\setminus U$ and~$\lambda'$ given by~\eqref{eq:flowstep} for the indicated split, we obtain
\begin{equation}\label{eq:recursion}
 \tau(P,\lambda)=
 \sum_{\substack{U\subsetneq P,\ \min P\in U\\ B(U,V)\lambda(U)>0}}
 [|B(U,V)|]_t\,\tau(U,\lambda'|_U)\,\tau(V,\lambda'|_V)\,.
\end{equation}
Exactly one child contains~$\min P$, so each unordered split occurs once. Once the split is fixed, any admissible tree on one child can be paired with any admissible tree on the other. This gives the product in~\eqref{eq:recursion}. A zero pairing fails the strict inequality before we divide by it. Both children are smaller than~$P$, so the recurrence terminates and gives~$T(\gamma)=\tau(P_{\rm root},\lambda)$ for the initial weight~\eqref{eq:liftweight}.

For the computations below write~$\zeta_j=\epsilon^j-b^{-1}\sum_{h=1}^b\epsilon^h$ for the perturbation on a list of length~$b$. All subsequent weights are polynomials of degree at most~$b$ with rational coefficients, since each update is linear with a nonzero integer denominator. Thus every sign test is exact. In a split such as~$13\mid2$, the digits on each side name a subset of labels. We use the same convention for sums, for instance~$\zeta_{13}=\zeta_1+\zeta_3$ and~$\lambda'_{13}=\lambda'(\{1,3\})$.

The following sign test shortens the examples. In a subtree rooted at~$P$, join two labels by an arrow~$i\to j$ when~$B(\gamma_i,\gamma_j)>0$. If the subtree contributes and~$|P|>1$, every source has positive incoming weight and every sink has negative incoming weight. Indeed, along the branch to a source~$i$, each update adds a nonpositive multiple of a positive crossing time to~$\lambda_i$, since~$B(a_R,\gamma_i)\le0$ at every ancestor~$R\subseteq P$. The last update is strictly negative and the final weight is zero. Reversing signs proves the assertion for sinks. An isolated label therefore rules out the subtree.

\subsection{A point on each surface}
In the coordinates chosen below the ideal of one point has a charge with entries zero or one. No symmetry factor or higher cover can occur. The arrow multiplicities determine the quantum integers. The blow-ups also test the order in which the perturbation resolves the splits.

\begin{proposition}\label{prop:point}
Let~$S$ be one of the surfaces in Section~\ref{sec:local}, $X=\Tot(K_S)$ and~$v=[\mathcal I_{P_0/S}]$ the class of the ideal sheaf of a point~$P_0\in S$. For its zero-section pushforward we have
\begin{equation}\label{eq:point}
 \overline\Omega_X(v;y)=\Omega_X(v;y)=y^{-2}+b_2(S)+y^2,\qquad
 \overline{\DT}_X(v)=2+b_2(S)\,.
\end{equation}
In the stated order the numerical values are~$3,4,4,5,6$, respectively.
\end{proposition}
\begin{proof}
Here~$p(v)=(0,0)$. For~$L=\OO(B_{o_N})$ the last line bundle is~$\OO$, with~$p(\OO)=(0,1)$, and the lower endpoint has slope~$-H\cdot D_{o_N}<0$. Each earlier~$T_i$ is the line bundle of a nonempty proper boundary chain. Its dual is acyclic by Lemma~\ref{lem:chain}. The ideal sequence therefore gives
\begin{equation*}
 d_i(v)=1-\chi(T_i^\vee),\qquad
 (d_{o_1}(v),\ldots,d_{o_N}(v))=(1,\ldots,1,0)\,.
\end{equation*}

In each case~$\Omega_*(d(v);y)=0$ by~\eqref{eq:attract}. There is just one partition in~\eqref{eq:trees}, with leaves~$\gamma_j=e_{o_j}$ for~$1\le j<N$. Thus we delete~$o_N$ in Figure~\ref{fig:quivers} and label the remaining vertices by their positions in~$o$. Write~$(UV)$ for the tree obtained by joining two subtrees~$U,V$. On~$\PP^2$ the only split has pairing~$3$. On each ruled surface only~$((12)3)$ contributes, with both pairings equal to~$2$.

Here are details of the enumeration. For a root split~$U\mid V$ with~$m=B(U,V)\ne0$, cancellation of the constant terms gives
\begin{equation*}
 \lambda'_j=\zeta_j-\frac{\zeta_U}{m}\theta(\gamma_j),
 \qquad \zeta_U=\sum_{j\in U}\zeta_j\,.
\end{equation*}
For example, at~$12\mid3$ on the two ruled surfaces, the coefficient of~$\epsilon$ in~$\lambda'_1$ is respectively~$1/3$ and~$1/6$. For either of the other two splits, the pairing vanishes or the two-label child fails the sign test.

On~$\dP_2$ and~$\dP_3$ there are respectively seven and fifteen unordered root splits. To check them, take~$1\in U$, discard~$m=0$ and test the sources and sinks of each nonsingleton child using the displayed formula. On~$\dP_2$ the unperturbed weight is~$(2,1,-1,-2)$. The test leaves~$123\mid4$ and~$134\mid2$. Repeating the test inside the three-label child gives~$(((12)3)4)$ and~$(((13)4)2)$, with products~$[2]_t^2$ and~$1$.

On~$\dP_3$ the unperturbed weight is~$(1,1,0,-1,-1)$. The surviving root splits are~$123\mid45$, $1235\mid4$ and~$1345\mid2$. At the first split the crossing time is~$1+\zeta_{123}/2$. Hence

\begin{equation*}
 \lambda'_4=\zeta_4+\zeta_{123}/2=(\zeta_4-\zeta_5)/2>0,\qquad
 \lambda'_{12}=\zeta_{12}-\zeta_{123}=-\zeta_3>0\,.
\end{equation*}
The two children can split as~$4\mid5$ and~$12\mid3$. The latter split gives~$\lambda''_1=\zeta_1-\zeta_{123}/2+\zeta_3$ with leading term~$2\epsilon/5$, so~$1\mid2$ also passes. This accounts for the product~$[2]_t^2[1]_t^2$. For~$1235\mid4$ the only surviving split of~$1235$ is~$12\mid35$. For~$1345\mid2$ the next splits are~$134\mid5$ and~$13\mid4$. Every pairing in these last two trees has absolute value one.

The respective sums are~$[3]_t$, $[2]_t^2$ on both ruled surfaces, $[2]_t^2+1$ and~$[2]_t^2+2$. Since~$[2]_t^2=y^{-2}+2+y^2$ and the blow-up formula gives~$b_2(S)=N-2$ (also clear from the two rulings on~$\FF_0$), we obtain~\eqref{eq:point}. Rank one excludes multiple covers.
\end{proof}

There is a geometric check. For a rank-one torsion-free sheaf~$E$ of class~$v$, the double dual~$E^{\vee\vee}$ is~$\OO_S$ and~$E^{\vee\vee}/E$ has length one. The moduli space is~$\operatorname{Hilb}^1 S=S$, giving the same answer by Corollary~\ref{cor:stable}.

For~$(r,c_1,c_2)=(1,0,1)$, the five values in~\eqref{eq:point} agree with the canonical indices of Beaujard, Manschot and Pioline~\cite[\S3.3, p.~26, \S4.1.2, p.~35, \S4.2, p.~39, (5.57), (5.72)]{BMP}.

The comparison uses the sheaf classes. The zero entry comes first in their quiver coordinates and last in our order~$o$.

The plane and quadric answers also occur in~\cite[(2.13), \S5.4]{BDLP} and~\cite[p.~27]{LPR}, with vectors~$(0,1,1)$ and~$(0,1,1,1)$, respectively.

\subsection{Two ways to double a point}
On the plane we can double the class of the point ideal or ask for the ideal of a length-two subscheme. Both operations allow distinct leaves of equal charge. Only the first produces a multiple of the original charge.

\begin{example}\label{ex:plane}
On~$S=\PP^2$ take~$L=\OO(2)$. Let~$P_0$ be a point and~$Z\subset S$ a subscheme of length two. Writing dimension vectors as strings of digits, we obtain
\begin{equation*}
 v_{\rm d}=2[\mathcal I_{P_0/S}],\qquad d(v_{\rm d})=220,\qquad
 v_{\rm h}=[\mathcal I_{Z/S}],\qquad d(v_{\rm h})=221,\qquad \operatorname{length}(Z)=2\,.
\end{equation*}
The first class has rank two and admits strictly semistable objects. The second has rank one and uses all three vertices. The vertex weights~$\theta$ are~$(6,-6,0)$ and~$(3,-3,0)$, respectively.

To see the distinction already at the input, let~$r=r(v)$, $c_1(v)=f[\text{line}]$ and~$e=e(v)$. The bundles are~$\OO(2),\OO(1),\OO$, so~\eqref{eq:rr} gives
\begin{equation*}
 (d_1,d_2,d_3)=(r+2f-e,\ r+f-e,\ -e)\,.
\end{equation*}
Conversely, given~$d(v)=(a,b,c)$ we recover~$r=2b-a-c$, $f=a-b$ and~$e=-c$. Both classes have~$f=0$. The first has~$(r,e)=(2,0)$ and the second has~$(r,e)=(1,-1)$. Both reduced polynomials lie strictly between those of~$\OO(-1)$ and~$\OO$.

These coordinates agree with~\cite[(5.2)]{Mai}, where degree is taken against a line. Replacing the line by three times the line multiplies the slope coordinate by three and preserves the order. All three plane examples have degree zero and~$e<r$, so the comparison with the cut quiver in these cases already follows from~\cite[Theorems~5.4--5.5]{Mai}.
\end{example}

For~$L=\OO(2)$, the vector~$(-e,r+f-e,r+2f-e)$ of~\cite[\S4.1, (4.3)]{ABQ} is our vector in reverse order. All three plane examples have~$f/r=0$ and~$e<r$. The indices there are in the plus convention. Writing~$D=d(v)$, we convert the unbarred index to our signed convention by multiplying by~$(-1)^{1-\chi_Q(D,D)}$ by~\cite[(1.1)--(1.5), Remark~1.3]{ABQ}. We compare the unbarred terms before applying our cover formula.

For both classes the first two entries of the dimension vector are~$2$. At either vertex we may take one block of size two or two unit blocks. Write~$u,w\in\{1,2\}$ for the respective numbers of blocks and label them in vertex order. For~$221$ append a unit block at vertex three. Put~$l=l_2(y)=1/(2(y+y^{-1}))$. Each unsplit entry contributes~$l$ and each pair of unit blocks contributes~$1/2!$. Thus the common multiplier of the tree sum in~\eqref{eq:trees} is~$l^{4-u-w}/(u!\,w!)$.

\begin{example}\label{ex:split}
For~$220$ with~$(u,w)=(1,2)$ the leaves are~$(2e_1,e_2,e_2)$. Their weights are~$12+\zeta_1$, $-6+\zeta_2$ and~$-6+\zeta_3$, with the perturbations centered on three labels. At~$1\mid23$ the child~$23$ cannot split because its pairing is zero. At~$13\mid2$ we have~$m=6$ and
\begin{equation*}
 \lambda'_1=\zeta_1+2\zeta_2=\zeta_2-\zeta_3=\epsilon^2-\epsilon^3>0\,.
\end{equation*}
The split~$1\mid3$ therefore contributes. The competing split~$12\mid3$ gives~$\lambda'_1=\zeta_3-\zeta_2<0$, so its child fails. The sole tree contributes~$l[6]_t^2/2!$ including the symmetry factor.
\end{example}

\begin{example}\label{ex:five}
For~$221$ with~$(u,w)=(2,2)$ the labels carry charges~$(e_1,e_1,e_2,e_2,e_3)$. Set~$\zeta_j=\epsilon^j-\tfrac15\sum_{h=1}^5\epsilon^h$. At~$1345\mid2$ the pairing is~$-3$ and the sum on the first child is~$-3-\zeta_2$. The update~\eqref{eq:flowstep} gives, in the order~$1,3,4,5$,
\begin{equation*}
 (\zeta_1-\zeta_2,\ \zeta_3+\zeta_2,\ \zeta_4+\zeta_2,\ \zeta_5)\,.
\end{equation*}
The three subsequent pairings are all~$3$. At~$134\mid5$ the first sum is~$-\zeta_5>0$. This split adds~$\zeta_5$ to the weight at~$1$ and leaves the weights at~$3,4$ fixed. At~$14\mid3$ the first sum is~$-(\zeta_3+\zeta_2)>0$. At~$1\mid4$ the test reduces to
\begin{equation*}
 \zeta_1-\zeta_2+\zeta_5+2(\zeta_3+\zeta_2)
 =\zeta_3-\zeta_4=\epsilon^3-\epsilon^4>0\,.
\end{equation*}
Thus the tree contributes~$[3]_t^4/(2!\,2!)$. Exchanging the positions of labels~$3$ and~$4$ would reverse the last sign.
\end{example}

\begin{proposition}\label{prop:double}
For~$X=\Tot(K_{\PP^2})$ with anticanonical polarization on the plane and cotangent orientation, let~$v_{\rm d},v_{\rm h}$ be the classes of Example~\ref{ex:plane}. With~$l=l_2(y)$ and~$t=-y$, their rational refinements are
\begin{align}
 \overline\Omega_X(v_{\rm d};y)
 &=l^2[12]_t+l[6]_t^2+\tfrac14[6]_t[3]_t^2
   =[6]_t+l[3]_{-y^2}\,,\label{eq:double}\\
 \overline\Omega_X(v_{\rm h};y)
 &=\big(l[6]_t+\tfrac12[3]_t^2\big)^2=[3]_t^2\,.\label{eq:hilb}
\end{align}

The corresponding unbarred invariants are~$[6]_t$ and~$[3]_t^2$.
\end{proposition}
\begin{proof}
Let~$T_{220}(u,w)$ and~$T_{221}(u,w)$ denote the tree sums for the indicated lists of blocks, before multiplying by the common factor. We claim that
\begin{equation*}
 T_{220}(u,w)=[6]_t^{u-1}\left[\frac{12}{uw}\right]_t^{w},
 \qquad
 T_{221}(u,w)=\left[\frac6u\right]_t^u\left[\frac6w\right]_t^w\,.
\end{equation*}
We verify these formulas by the sign test of Section~\ref{sec:recurrence}. Call the three vertex types~$\mathsf A,\mathsf B,\mathsf C$ in cyclic order, so that a block of size~$k$ pairs with one of size~$k'$ at the next vertex by~$3kk'$. Subscripts on block types indicate labels. The perturbations satisfy~$\zeta_1>0$ and~$\zeta_j<0$ for~$j>1$, with~$\zeta_i>\zeta_j$ if~$i<j$.

First consider two types linked by arrows in one direction. All source weights must be positive and all sink weights negative. For one block against two identical blocks these conditions suffice. The identical blocks cannot be siblings, since their pairing is zero. While together they receive the same increments, so their weights differ by~$\zeta_i-\zeta_j\ne0$ for their labels~$i,j$. When one separates, the update subtracts its absolute weight from the absolute weight available to the other. Thus only the copy of smaller absolute weight can separate first.

For~$220$ this gives the single factor~$[12]_t$ when~$u=w=1$ and the product~$[6]_t^2$ when~$u+w=3$. If~$u=w=2$, a split into two pairs either has zero pairing or leaves a monochromatic child. Separating label~$i$ changes the weight of its twin~$j$ to~$\zeta_j-\zeta_i$ and that of each opposite label~$k$ to~$\zeta_k+\zeta_i$. A pair sum is positive precisely when it contains label~$1$. Only~$i=2$ leaves the correct signs. The three absolute pairings are~$6,3,3$.

For~$221$ consider a node containing~$\mathsf C$ and total sizes~$\alpha,\beta$ of types~$\mathsf A,\mathsf B$. If the child without~$\mathsf C$ has sizes~$x,z$, its pairing with the other child is
\begin{equation*}
 3\big(x(\beta-z)-z(\alpha-x)+z-x\big)
 =3\big((\beta-1)x-(\alpha-1)z\big).
\end{equation*}
At the root this is~$3(x-z)$. The updated weight of~$\mathsf C$ is~$\zeta_b<0$, where~$b$ is its label. A mixed child of sizes~$(1,2)$ would leave~$\mathsf C$ a source. For~$(2,1)$ let~$i,j$ be the labels of the inside and outside~$\mathsf B$-blocks. The updated total weight of the two units of type~$\mathsf A$ is~$\zeta_j+\zeta_b-\zeta_i<0$ by its leading coefficient. Both possibilities fail. A child with just one type cannot split, since its internal pairings vanish. Hence a single block separates.

A double~$\mathsf B$ would again leave~$\mathsf C$ a source. If a unit~$\mathsf B$ with label~$i$ separates, the remaining sizes are~$(2,1,1)$. At the next split the side without~$\mathsf C$ must contain the other~$\mathsf B$ with label~$j$, since the displayed pairing is now~$-3z$. The first~$\mathsf A$-block, of size~$k$, has weight~$\zeta_1+k\zeta_i>0$, unchanged at this split. It cannot stay with~$\mathsf C$ as a sink. But the side containing both it and~$\mathsf B_j$ then has weight~$-\zeta_b$ or~$\zeta_1+\zeta_j$, both positive, whereas its pairing is negative.

It remains to separate an~$\mathsf A$-block. A double~$\mathsf A$ gives pairing~$6$ and leaves the~$\mathsf B$-blocks with positive weights against~$\mathsf C$. The two-type calculation gives~$w$ further factors~$[6/w]_t$. If a unit~$\mathsf A$ with label~$i$ separates, write~$j$ for the other~$\mathsf A$-label. The remaining sizes are~$(1,2,1)$. At the next split the side without~$\mathsf C$ must contain~$\mathsf A_j$ and has pairing~$3$. Each~$\mathsf B$-block of size~$k$ and label~$h$ has weight~$\zeta_h+k\zeta_i$, unchanged at this split. For~$i=1$ all these weights are positive, so every~$\mathsf B$ must stay with~$\mathsf C$. This leaves~$\mathsf A_j$ alone with negative weight~$\zeta_j-\zeta_i$. For~$i=2$ all the~$\mathsf B$-weights are negative, so every~$\mathsf B$ must join~$\mathsf A_j$. Their side has weight~$-\zeta_b>0$. After the split~$\mathsf A_j$ balances the negative~$\mathsf B$-weights. We obtain two factors~$[3]_t$ followed by~$w$ factors~$[6/w]_t$, proving the claim.

For~$220$, multiplying by~$l^{4-u-w}/(u!\,w!)$ and summing over~$u,w$ gives the three terms in~\eqref{eq:double}. The two choices with~$u+w=3$ each contribute~$l[6]_t^2/2$. For~$221$ the sums over~$u$ and~$w$ separate into identical factors, giving the square in~\eqref{eq:hilb}. To simplify, use
\begin{equation*}
 [6]_t=[3]_t(t^3+t^{-3}),\qquad
 [12]_t=[6]_t(t^6+t^{-6}),\qquad l=-1/(2(t+t^{-1}))\,.
\end{equation*}
Put~$a=t+t^{-1}$ and~$R=[3]_t$. Since~$[6]_t=aR(R-2)$, the factor squared in~\eqref{eq:hilb} is~$l[6]_t+R^2/2=R$. Dividing the first expression in~\eqref{eq:double} by~$[6]_t$ gives
\begin{equation*}
 \frac{t^6+t^{-6}}{4a^2}-\frac{R(R-2)}{2}+\frac{R^2}{4}
 =1-\frac{1}{2a^2}\,,
\end{equation*}
where~$t^6+t^{-6}=a^2(R-2)^2-2$. The correction to~$[6]_t$ is therefore~$lR(R-2)=l(t^4+1+t^{-4})$.

The double cover in~\eqref{eq:double} is~$l$ times the one-point answer at~$y^2$, by~\eqref{eq:cover}. Removing it gives~$\Omega_X(v_{\rm d};y)=[6]_t$. For~$v_{\rm h}$ the rank is one, so there is no subtraction.
\end{proof}

At~$y=1$ we obtain
\begin{equation*}
 \overline{\DT}_X(v_{\rm d})=-6+\tfrac34=-\tfrac{21}4,\qquad
 \Omega_X(v_{\rm d};1)=-6,\qquad \overline{\DT}_X(v_{\rm h})=\Omega_X(v_{\rm h};1)=9\,.
\end{equation*}

Geometrically every length-two plane scheme spans a unique line, since linear forms separate points and tangent directions. The kernel of restriction in families is a line subbundle by base change. Thus~$\operatorname{Hilb}^2\PP^2$ parametrizes degree-two divisors on the universal line, a projective plane bundle over the dual plane. Its polynomial gives the same answer by~\eqref{eq:stable}.

For comparison with~\cite[\S3.3, pp.~26--27]{BMP}, the plane vectors~$022$ and~$122$ become~$220$ and~$221$ by moving the first entry to the end. The corresponding sheaf data are~$(2,0,2)$ and~$(1,0,2)$, since~$c_2=r-e$ here. The canonical indices~$\Omega_c$ in those tables use our unbarred variable~$y$ by~\cite[(2.45)--(2.46)]{BMP}. In particular their rank-two polynomial, with its reciprocal terms restored, is~$-\sum_{j=0}^{5}y^{5-2j}=[6]_{-y}$. The difference between~$-6$ and~$-21/4$ is precisely the cover contribution in~\eqref{eq:double}.

For the length-two ideal one can also compare~\cite[(2.13), Figure~26]{BDLP}. Its charge is primitive even though two different pairs of identical leaves occur in Example~\ref{ex:five}.

\section{The local threefold and the numerical limit}\label{sec:normalization}

To interpret Theorem~\ref{thm:tree} on~$X$ we must justify the surface expression~\eqref{eq:normal} and explain why its logarithm gives the numerical count at~$y=1$. The first assertion uses the anticanonical twist. The second uses the Hall product at a fixed reduced polynomial.

\subsection{Reduction to the zero section}
The vanishing of the canonical field at a semistable point is the argument of Toda~\cite[Lemmas~2.3--2.4]{Toda}. Here we also need the identification over a base and the orientation on the local stack.

\begin{proposition}\label{prop:local}
Let~$S$ be a smooth complex del Pezzo surface, $H=-K_S$, $X=\Tot(K_S)$ and~$v\in K_{\rm num}(S)$.

For~$r(v)>0$, pushforward along~$i$ identifies the stack~$\MM_S(v)$ of~$H$-semistable torsion-free sheaves with the stack~$\MM_X(v)$ of semistable sheaves on~$X$. It preserves stability. The classical stacks are smooth of dimension~$-\chi_S(v,v)$ when nonempty.
\end{proposition}
\begin{proof}
Since~$\pi$ is affine, a sheaf~$\mathcal E$ with proper support on~$X$ amounts to its pushforward~$E=\pi_*\mathcal E$ together with an action of~$K_S^{-1}$, or equivalently a morphism~$\phi:E\to E(K_S)$. Subsheaves are the~$\phi$-invariant subsheaves. Torsion is invariant, so purity makes~$E$ torsion-free.

Let~$E_1$ be the first term of the Gieseker Harder--Narasimhan filtration of~$E$. Twisting by~$K_S=-H$ translates the polynomial variable by~$m\mapsto m-1$. Hence every factor of~$E(K_S)$ has smaller reduced polynomial than~$E_1$ and~$\phi(E_1)=0$. If~$E_1$ were proper it would destabilize the pair. Thus~$E_1=E$, so~$E$ is semistable and~$\phi=0$. Conversely, when~$\phi=0$ every subsheaf is invariant, giving both assertions about stability.

The vanishing of~$\Hom_S(E,E(K_S))$ gives~$\Ext^2_S(E,E)=0$ by Serre duality. The tangent complex~$\RHom_S(E,E)[1]$ therefore has cohomology only in degrees~$-1,0$. The derived surface stack is smooth here, of dimension~$-\chi_S(v,v)$.

By Kinjo~\cite[Theorem~5.1]{Kin}, pushforward identifies the derived stack on~$X$ over the surface stack with its $(-1)$-shifted cotangent stack. The two semistable opens correspond under inverse image, since this can be checked on geometric points. Over a smooth base the classical truncation of the shifted cotangent stack maps isomorphically to that base~\cite[\S4.2.6]{Bu}. Since~$\pi_*i_*=\mathrm{id}$, the inverse is~$i_*$, also for families over nonreduced bases.
\end{proof}

The expression~\eqref{eq:normal} is the local DT stack coefficient with the cotangent orientation. Indeed the motivic Behrend weight of a smooth base of stack dimension~$m$ in this shifted cotangent construction is~$\mathbb L^{-m/2}$~\cite[\S4.3.7]{Bu}, where~$\mathbb L$ is the affine-line class and~$\mathbb L^{1/2}$ is realized as~$-y$. Proposition~\ref{prop:local} supplies the required base. The semistable stacks are general linear group quotients by the Quot construction. For fixed~$v$, boundedness permits a single twist making all sheaves globally generated with vanishing higher cohomology. A basis of sections then presents the stack by the open locus of quotients with that basis, modulo change of basis. We use the linear part of~\cite[\S\S4.1--4.3]{Bu}.

\subsection{Integrating the logarithm}
A fixed reduced polynomial may occur for many first Chern classes. We first check that only finitely many of them enter a coefficient calculation.

\begin{lemma}\label{lem:finite}
Let~$S$ be a smooth complex del Pezzo surface with~$H=-K_S$. Fix a reduced polynomial~$p$ and an integer~$R\ge1$. Only finitely many numerical classes of rank between~$1$ and~$R$ have a semistable torsion-free sheaf of reduced polynomial~$p$.
\end{lemma}
\begin{proof}
For a stable sheaf~$F$ of class~$v$, simplicity gives~$\dim\End(F)=1$. Serre duality gives~$\Ext^2(F,F)=0$ since twisting by~$-H$ strictly decreases the reduced polynomial. Thus Riemann--Roch gives
\begin{equation*}
 2r(v)e(v)-r(v)^2-r(v)h(v)-c(v)^2=\chi_S(v,v)\le1\,.
\end{equation*}
At fixed rank and~$p$, both~$h(v)$ and~$e(v)$ are fixed, so this bounds~$c(v)^2$ from below. The intersection form is negative definite on~$H^\perp$ by the Hodge index theorem. Since the projection of~$c(v)$ on~$\mathbb R H$ is fixed, only finitely many lattice points occur. A semistable sheaf has at most~$R$ stable Jordan--H\"older factors of the same reduced polynomial and positive rank, which proves the assertion.
\end{proof}

By Lemma~\ref{lem:finite} we can multiply series supported on these classes in the completion by rank. Empty stacks contribute zero.

We may therefore compare ordinary logarithms one degree at a time. The numerical equality between slope and Gieseker counts at the anticanonical polarization uses the vanishing of equal-slope brackets~\cite[Lemma~2.10]{Toda}. We use the same vanishing for virtual Poincar\'e polynomials, as in~\cite[(4.11), Remark~4.3]{MM}.

\begin{proposition}\label{prop:numeric}
For~$S,H,X,v$ as in Proposition~\ref{prop:local} with~$r(v)>0$, the two refined invariants of~\eqref{eq:sheaf} are regular at~$y=1$. The generalized DT invariant with cotangent orientation satisfies
\begin{equation}\label{eq:numeric}
 \overline{\DT}_X(v)=\lim_{y\to1}\overline\Omega_X(v;y)
 =\sum_{\substack{k\ge1\\v=ku}}\frac{\Omega_X(u;1)}{k^2}\,.
\end{equation}
\end{proposition}
\begin{proof}
Fix~$p=p(v)$. We first express the ordinary logarithm as the integral of a Hall algebra element. We then show that multiplying by~$s$ cancels its possible pole.

For the local threefold we use the linear stack construction of Bu~\cite[(4.2.4.1), (4.2.6.1)]{Bu}. This avoids invoking the compact embeddability hypothesis of~\cite[\S6.7]{JS}. Take the smooth stack of all semistables of polynomial~$p$, including zero, with trivial stability on this category. It is open in the stack of sheaves, is closed under extensions, direct sums and summands, and has quasi-compact components by Gieseker boundedness. Scalars act by tensoring families with line bundles from the base. Graded objects are sums of their weight spaces and filtrations with fixed graded classes are given by locally closed flag-Quot conditions. Thus the linear stack and filtration hypotheses in~\cite[\S\S2.2--2.3, 3.1, 4.1]{Bu} hold. We sum over components of the same numerical class.

Let~$\mathbf1_a$ be the class of the stack of semistables of class~$a$ at~$p$ in its Hall algebra. With~$*$ denoting the Hall product in subobject-first order, the Hall logarithm is~\cite[(3.4)]{JS}~\cite[(4.1.2.1)]{Bu}
\begin{equation*}
 \epsilon_v=\sum_{n\ge1}\frac{(-1)^{n-1}}{n}
 \sum_{\substack{a_1+\cdots+a_n=v\\r(a_j)>0,\ p(a_j)=p}}
 \mathbf1_{a_1}*\cdots *\mathbf1_{a_n}\,.
\end{equation*}

The product counts filtrations with the indicated successive factors. The rank of~$v$ bounds~$n$. For fixed subobject~$F$ of class~$a$ and quotient~$G$ of class~$b$ the stack of extensions is~$[\Ext^1(G,F)/\Hom(G,F)]$ on the surface. Indeed, the middle term is again semistable at~$p$, so Proposition~\ref{prop:local} identifies these filtrations on~$S$ and~$X$. We have~$\Ext^2(G,F)=0$ by the same twist argument. Stratifying the base by the ranks in a complex computing relative Hom gives vector bundle stacks of rank~$-\chi_S(b,a)$, with factor~$q^{-\chi_S(b,a)}$.

After normalizing the middle term, the excess exponent of~$t$ is
\begin{equation*}
 \chi_S(a+b,a+b)-\chi_S(a,a)-\chi_S(b,b)-2\chi_S(b,a)
 =\chi_S(a,b)-\chi_S(b,a)=0
\end{equation*}
by~\eqref{eq:skew}. Iterating over the filtration gives the ordinary product in~\eqref{eq:sheaf}.

Write~$J_v(y)$ for the result of forgetting the map of~$\epsilon_v$ to the stack of objects and applying~$P$ linearly. We have proved
\begin{equation*}
 [z^v]\log I_p=t^{\chi_S(v,v)}J_v(y),\qquad
 \overline\Omega_X(v;y)=s\,t^{\chi_S(v,v)}J_v(y)\,.
\end{equation*}
By the no-pole theorem~\cite[Theorem~4.1.6(i)]{Bu}, $\epsilon_v$ has virtual rank one. The integral of~$(1-\mathbb L)\epsilon_v$ is therefore regular~\cite[\S\S3.1.5--3.1.6]{Bu}, so~$(1-y^2)J_v(y)$ has a value at~$y=1$. This is the Euler characteristic of that regular integral. With~$s=(1-y^2)/y$ the linear motivic and numerical prescriptions of~\cite[(4.3.7.1), (4.2.6.1)]{Bu} give
\begin{equation*}
 \lim_{y\to1}\overline\Omega_X(v;y)
 =(-1)^{\chi_S(v,v)}\left[(1-y^2)J_v(y)\right]_{y=1}
 =\overline{\DT}_X(v)\,.
\end{equation*}

In~\eqref{eq:cover} the coefficient of~$\Omega_X(v;y)$ is one. All other terms have smaller rank and the multipliers~$s(y)/(k s(y^k))$ tend to~$1/k^2$. Induction proves regularity of~$\Omega_X$ at~$1$ and yields~\eqref{eq:numeric}.
\end{proof}

We use the name BPS index without a general assertion of integrality. In the absence of properly semistable objects the normalization can often be read directly from the moduli space.

\begin{corollary}\label{cor:stable}
In Proposition~\ref{prop:numeric} assume~$\gcd(r(v),h(v),e(v))=1$ and that the moduli space~$M$ is nonempty. It is smooth and projective of dimension~$m=1-\chi_S(v,v)$. With~$\chi_{\rm top}$ denoting topological Euler characteristic, we have
\begin{equation}\label{eq:stable}
 \Omega_X(v;y)=t^{-m}P(M),\qquad
 \overline{\DT}_X(v)=(-1)^m\chi_{\rm top}(M)\,.
\end{equation}

In particular the numerical count is the Behrend-weighted Euler characteristic of~$M$.
\end{corollary}
\begin{proof}
A proper factor of rank~$r'$ at the same reduced polynomial would have both~$r'h/r$ and~$r'e/r$ integral. Coprimality forces~$r\mid r'$, which is impossible for~$0<r'<r$. Thus the entire Gieseker moduli space consists of stable sheaves and is projective~\cite[Theorem~2.24, Remark~2.25(2)--(3)]{Mai}. Here the surface is smooth projective and~$K_S\cdot H<0$. Proposition~\ref{prop:local} gives smoothness and the dimension after accounting for scalar automorphisms.

The determinant of the derived fiber of the universal sheaf on the stack has scalar weight~$r$. The determinants of cohomology of its twists by~$H$ and by zero have weights differing by~$rH^2+h$, and the untwisted weight is~$e$. A tensor product of integral powers therefore has weight one. Twisting the universal sheaf by the inverse of this line kills its scalar action and gives descent to~$M$. Thus~$P(\MM_S(v))=P(M)/(q-1)$. There is no decomposition of~$v$ into two or more nonempty classes at~$p(v)$, so~$s/(q-1)=t^{-1}$ proves the first equality in~\eqref{eq:stable}. At~$y=1$ this gives the second equality.

For a stable coarse moduli space~$M$ with Behrend function~$\nu_M$, write~$\chi_c$ for Euler characteristic with compact supports. The weighted Euler characteristic is~$\chi_c(M,\nu_M)=\sum_{j\in\ZZ} j\,\chi_c(\nu_M^{-1}(j))$. On a smooth space of pure dimension~$m$ the function is constant~$(-1)^m$~\cite[Proposition~1.8(i)]{Beh}. Hence the weighted and signed Euler characteristics agree.
\end{proof}

\subsection{What the refinement records}

For comparison, let~$\mathfrak N$ be the truncation of an oriented $(-1)$-shifted symplectic moduli stack. Write~$\mathbb L^{1/2}$ also for the half Tate object in the monodromic theory. The normalized DT complex~$\varphi_{\mathfrak N}$ is locally described by vanishing cycles. Compactly supported DT cohomology is~$\mathbb H_c^*(\mathfrak N,\varphi_{\mathfrak N})$ in this convention~\cite[\S5.1]{Kin}~\cite[\S6.2.1]{Sym}. For an almost symmetric stack with affine diagonal, quasi-compact graded points and good moduli space~$g:\mathfrak N\to N$, the first BPS sheaf of~\cite[\S7.1]{Sym} is
\begin{equation*}
 \mathrm{BPS}^{(1)}_{\mathfrak N}={}^{p}\!H^0\bigl(\mathbb L^{-1/2}\otimes Rg_*\varphi_{\mathfrak N}\bigr)\,.
\end{equation*}
Here~${}^{p}\!H^0$ denotes zeroth perverse cohomology. In the linear setting of~\cite[\S10.2.12]{Sym} one takes ordinary hypercohomology of this sheaf on~$N$ to get BPS cohomology. The two logarithms in~\eqref{eq:sheaf} act on series over~$\mathbb Q(y)$. The rational refinement can have a denominator even for a multiple of a line bundle. For example, Theorem~\ref{thm:all} gives
\begin{equation*}
 \overline\Omega_X(2[\OO_{\PP^2}];y)=\frac{1}{2(y+y^{-1})}\,.
\end{equation*}
Equality after realization does not imply an isomorphism of the underlying complexes, mixed Hodge structures or BPS sheaves.

\section{The algebras of the five cuts}\label{sec:cut}
We now prove the geometric assertions behind Theorem~\ref{thm:comparison}. First we realize the cut algebra~$R$ as the opposite endomorphism algebra of the line bundles defining the charge. The same computation determines its Euler form, which sets the power of~$t$ in the stack series.

\subsection{Boundary sections}
Use the vertex order~$o$ of Section~\ref{sec:trees}. The dashed arrows in Figure~\ref{fig:quivers} form the cut~$I$. They differ from the cuts of~\cite[Figures~1, 2 and~4]{Xing} on~$\PP^2$, $\FF_0$ and~$\dP_2$. Every remaining arrow goes forward in~$o$, so the quiver~$Q'$ is acyclic. In the potentials of~\cite[Figures~1--5, (3), (5), (6), (11), (15)]{Xing} each cyclic word contains exactly one arrow of~$I$. Rotating to that arrow and deleting it gives the two paths in its relation, one from each of the two words containing it. We reverse the printed products to write paths in traversal order. For example, cutting at~$\mathtt g$ on the plane gives~$\mathtt{bf=ce}$.

Table~\ref{tab:cut} assigns a section to each surviving arrow in the order of the letters in the third column. A digit~$i$ denotes the canonical section of~$\OO_S(D_i)$, and juxtaposition denotes multiplication. Thus~$34$ means the product for~$D_3+D_4$. The relations are in the order of the deleted arrows. An arrow~$j\to i$ gives a relation from~$i$ to~$j$.

\begin{table}[htbp]
\centering\small
\caption{Boundary sections and relations for the cuts in Figure~\ref{fig:quivers}.}\label{tab:cut}
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lclll@{}}
\toprule
$S$ & Deleted & Surviving & Sections & Relations\\
\midrule
$\PP^2$ & $\mathtt{ghi}$ & $\mathtt{abcdef}$ & $1,2,3,1,2,3$ & $\mathtt{bf=ce,\ cd=af,\ ae=bd}$\\
$\FF_0$ & $\mathtt{gh}$ & $\mathtt{abcdef}$ & $1,3,2,4,1,3$ & $\mathtt{bde=adf,\ acf=bce}$\\
$\FF_1$ & $\mathtt{efg}$ & $\mathtt{abcdhij}$ & $1,3,2,4,2,4,3$ & $\mathtt{ib=jd,\ had=iac,\ jc=hb}$\\
$\dP_2$ & $\mathtt{cdk}$ & $\mathtt{abefghij}$ & $1,34,3,1,2,4,5,23$ & $\mathtt{fib=ehia,\ ega=fj,\ hj=gb}$\\
$\dP_3$ & $\mathtt{fkl}$ & $\mathtt{abcdeghij}$ & $1,2,3,4,5,45,56,16,12$ & $\mathtt{abcde=gcj,\ gi=ahd,\ hj=bie}$\\
\bottomrule
\end{tabular}
\end{table}

We first compute the dimensions of the spaces of sections in which the paths take their values.

\begin{lemma}\label{lem:chain}
Let~$C$ be the sum of a nonempty proper interval of consecutive boundary curves on a surface in Table~\ref{tab:cut}. Then~$\OO_S(-C)$ is acyclic, and~$\OO_S(C)$ has no higher cohomology. Moreover
\begin{equation}\label{eq:sections}
 h^0(\OO(C))=\sum_{D_i\subset C}(2+D_i^2)=H\cdot C\,.
\end{equation}
\end{lemma}
\begin{proof}
The chain is connected and has arithmetic genus zero, as follows by adjoining one projective line at a time at a single reduced point. Thus restriction from~$\OO_S$ to~$\OO_C$ induces an isomorphism in every cohomological degree, since~$S$ is rational. Its kernel~$\OO_S(-C)$ is acyclic.

To compute~$\OO_S(C)$, adjoin each component~$D_i$ to the preceding interval~$C'$ and use
\begin{equation*}
 0\longrightarrow\OO_S(C')\longrightarrow\OO_S(C'+D_i)
 \longrightarrow\OO_{D_i}(C'+D_i)\longrightarrow0\,.
\end{equation*}
The last term has degree~$D_i^2$ for the first component and~$D_i^2+1$ thereafter. Each degree is at least~$-1$, giving the vanishing by induction. Counting sections starts with~$h^0(\OO_S)=1$. The first increment is~$1+D_i^2$ and the others are~$2+D_i^2$. Adjunction gives~$2+D_i^2=H\cdot D_i$.
\end{proof}

\subsection{Paths and the Euler form}

\begin{proposition}\label{prop:cut}
For a row of Table~\ref{tab:cut} and any line bundle~$L$ on~$S$, put~$T=\bigoplus_{i=1}^N T_i$ as in~\eqref{eq:bundles}. Then~$T$ is a tilting bundle, and the section labels give~$R\simeq\End_S(T)^{\rm op}$. For dimension vectors~$a,b$ of finite-dimensional left~$R$-modules the Euler form, defined by the alternating sum of Ext dimensions, is
\begin{equation}\label{eq:bound}
 \chi_R(a,b)=\sum_i a_i b_i-\sum_{i\to j\ \text{in }Q'}a_i b_j
                     +\sum_{j\to i\ \text{in }I}a_i b_j\,.
\end{equation}
\end{proposition}
\begin{proof}
We first use the cohomology of chains to obtain a full strong collection. We then compare paths with monomials in boundary sections. The same count gives the projective dimension vectors, from which we recover the Euler form.

For~$i<j$ the quotient~$T_{o_i}\otimes T_{o_j}^{\vee}$ is the line bundle of the interval from~$o_i$ through~$o_{j-1}$. Lemma~\ref{lem:chain} gives both the forward vanishing in positive degrees and the reverse vanishing in every degree.

Thus~$T_{o_N},\ldots,T_{o_1}$ form a strong exceptional collection. By Riemann--Roch the Euler form factors through rank, numerical first Chern class and Euler characteristic. Its rank is therefore at most~$2+\rk\operatorname{Pic}(S)=N$. The unitriangular Euler matrix of the collection attains this bound. Its inverse is integral, so pairing with the collection expresses any numerical class as an integral linear combination of its members. Fullness now follows from Elagin--Lunts~\cite[Corollary~3.2]{EL}.

An arrow~$i\to j$ now acts by precomposition with~$T_j\to T_i$. Normalize the identifications of equivalent invariant divisors by the unique torus character having the required principal divisor. This convention respects multiplication. Each arrow label has divisor class~$B_j-B_i$. This can be checked by intersection with each~$D_k$, using the self-intersections in Section~\ref{sec:trees}, intersection one between distinct cyclic neighbors and zero otherwise. Boundary divisors generate the Picard group and numerical equivalence agrees with linear equivalence here. For example, on~$\dP_2$ one has~$D_1\sim D_3+D_4$ and~$D_2\sim D_4+D_5$. The two products in each relation have the same divisor and give the same section.

To see that the relations suffice, replace the section of~$D_k$ by a commuting variable~$z_k$. Let~$M_{ij}$ be the sum of the resulting monomials over arrows~$i\to j$ in~$Q'$. The path polynomial~$F_{ij}$ counting all paths from~$i$ to~$j$ is the corresponding entry of
\begin{equation*}
 F=1+M+\cdots+M^{N-1},\qquad
 F_{ij}=\mathbf 1_{i=j}+\sum_k F_{ik}M_{kj}\,.
\end{equation*}
Indeed, the last arrow is unique and~$M$ is strictly upper triangular in the order~$o$. Computing the columns in this order gives coefficients at most two. The double occurrences are exactly the pairs in Table~\ref{tab:cut} and three further pairs obtained by extending them,
\begin{equation*}
 \mathtt{egb=ehj}\quad(\dP_2),\qquad
 \mathtt{ahj=abie},\quad \mathtt{gie=ahde}\quad(\dP_3).
\end{equation*}
For instance, on~$\dP_3$ the paths from~$1$ to~$6$ ending in~$\mathtt e$ are
$\mathtt{abcde,abie,ahde,gcde,gie}$, and those ending in~$\mathtt j$ are~$\mathtt{abcj,ahj,gcj}$. The three equalities leave five products, as required by~\eqref{eq:sections}.

In general, evaluating the recurrence at~$z_k=1$ for all~$k$ and subtracting one for each double occurrence gives~$\sum_{i\le k<j}(2+D_{o_k}^2)$ products from~$o_i$ to~$o_j$ for~$i<j$. Each pair is identified by a relation. Distinct monomials give independent sections because their ratios to a fixed torus eigenvector are distinct characters up to scalars. Lemma~\ref{lem:chain} therefore identifies every path space modulo relations with the corresponding Hom space, proving the algebra assertion.

Let~$S_i$ be the vertex simple and~$P_i$ its projective cover. All composition factors of~$\operatorname{rad}P_i$ occur strictly later in~$o$. Descending induction gives finite projective dimension for each simple and hence for every finite-dimensional module. Thus the Euler form is additive in both variables. Put~$C_{ij}=\dim(P_i)_j$, the number of path classes from~$i$ to~$j$ including empty paths, and~$E_{ij}=\chi_R(S_i,S_j)$. Then~$CE=1$ since~$\chi_R(P_i,S_j)=\mathbf 1_{i=j}$. To compute the inverse let~$a_{kj}$ count surviving arrows~$k\to j$ and~$b_{kj}$ deleted arrows~$j\to k$. Substitution of
\begin{equation*}
 C_{o_i o_j}=\sum_{i\le l<j}(2+D_{o_l}^2)\qquad (i<j)
\end{equation*}
gives in each row of Table~\ref{tab:cut}
\begin{equation*}
 C_{ij}-\sum_k C_{ik}a_{kj}+\sum_k C_{ik}b_{kj}=\mathbf{1}_{i=j}\,.
\end{equation*}
Since the ordered path matrix is unitriangular, the right inverse just obtained equals its inverse, proving~\eqref{eq:bound}. For instance the~$(3,2)$ entry on~$\dP_2$ is~$5-2\cdot3-2+2+1=0$.
\end{proof}

\section{The Gieseker weight}\label{sec:hearts}

The equivalence given by~$T$ need not send a subsheaf to a submodule. To compare the two stability tests we use a third heart, obtained by tilting coherent sheaves at~$p$. Its weight is nonnegative. Its objects of weight zero will describe the common semistable category.

Fix a row of Table~\ref{tab:cut}, a line bundle~$L$ and a pair~$p=(\mu,\nu)$ satisfying~\eqref{eq:window} with~$p$ in place of~$p(v)$. We keep these assumptions throughout this section and Section~\ref{sec:comparison}. Both inequalities are strict in the lexicographic order, as in~\cite[(4.5)]{Mai}. Write~$D^b(S)$ for the bounded derived category of coherent sheaves and~$D^b(R)$ for that of finite-dimensional left~$R$-modules. Proposition~\ref{prop:cut} gives a full strong exceptional collection on the smooth projective surface~$S$. Bondal's tilting equivalence in the conventions of~\cite[Theorem~2.30, (4.1)--(4.3)]{Mai} and its map on numerical classes are
\begin{equation}\label{eq:charge}
 \Phi=\RHom_S(T,-)[1]\colon D^b(S)\xrightarrow{\sim}D^b(R),\qquad
 d\colon K_{\rm num}(S)\xrightarrow{\sim}\ZZ^{Q_0}\,.
\end{equation}
Right modules over~$\End_S(T)$ are left modules over~$R$. The shift gives~$d_i(v)=-\chi_S(T_i,v)$, as in~\eqref{eq:bundles}. Write~$\BB$ for the heart in~$D^b(S)$ that~$\Phi$ identifies with these modules. We use the same letter for an object of~$\BB$ and its module.

For a complex~$E$ on~$S$ put~$[E]=\sum_j(-1)^j[H^j_{\Coh}(E)]$ using coherent cohomology. Recall the weights~$w$ and~$\eta$ from~\eqref{eq:w}. Subscripts~$1,2$ denote coordinates. Maiorana uses nonnegative weights on subobjects~\cite[Definition~2.3, (2.14), Lemma~2.26(2)]{Mai}. For the same polarization his ordered coefficients on a class~$u$ at a target~$v$ are~$-r(v)w(u)$ with~$p=p(v)$. We use nonpositive weights. For~$M\in\BB$ we have~$w([M])=\eta(\dim M)$, which we abbreviate to~$w(M)$. For a sheaf~$E$ of positive rank the sign of~$w(E)$ compares~$p(E)$ with~$p$. A nonzero torsion sheaf has positive weight by ampleness in dimension one and by length in dimension zero.

\subsection{The two hearts}
Filter a coherent sheaf by its torsion subsheaf and the Gieseker Harder--Narasimhan filtration of its torsion-free quotient. Let~$\TT$ consist of sheaves whose quotient has all factors strictly above~$p$, and~$\FFm$ of torsion-free sheaves with all factors at or below~$p$, including zero. The filtration gives a short exact sequence with subobject in~$\TT$ and quotient in~$\FFm$. There are no maps from~$\TT$ to~$\FFm$ by semistability of the factors and torsion-freeness of the target. Thus~$(\TT,\FFm)$ is a torsion pair.

The tilted heart~$\DD$ consists of complexes with coherent cohomology only in degrees~$-1,0$, in~$\FFm,\TT$ respectively~\cite[\S2.1]{Mai}. For a heart~$\mathcal H$ we write~$H^j_{\mathcal H}$ for its cohomology functors and~$D_{\mathcal H}^{[a,b]}$ for objects with cohomology confined to~$[a,b]$. We use~$D_{\mathcal H}^{\le b}$ and~$D_{\mathcal H}^{\ge a}$ when only the upper or the lower bound is imposed.

\begin{lemma}\label{lem:commontilt}
Under~\eqref{eq:window} the two hearts satisfy
\begin{equation}\label{eq:amplitude}
 \DD\subset D_{\BB}^{[-1,0]},\qquad \BB\subset D_{\DD}^{[0,1]}\,.
\end{equation}
The weight~$w$ is nonnegative on~$\DD$. The nonzero objects of weight zero in~$\DD$ are precisely the shifts~$F[1]$ of Gieseker semistable torsion-free sheaves of reduced polynomial~$p$. Each such~$F$ belongs to~$\BB$.
\end{lemma}
\begin{proof}
The upper endpoint of~\eqref{eq:window} gives~$\Hom_S(T,G)=0$ for~$G\in\FFm$, since every line bundle~$T_i$ is stable of reduced polynomial greater than~$p$. At the lower endpoint, every~$T_i(K_S)$ lies strictly below~$p$, so Serre duality gives
\begin{equation*}
 \Ext^2_S(T,E)=\Hom_S(E,T(K_S))^*=0\qquad(E\in\TT)\,.
\end{equation*}
A semistable sheaf~$F$ at~$p$ belongs to~$\FFm$, so~$\Hom_S(T,F)=0$. Since~$p(T_i(K_S))<p(F)$ for every~$i$, we also have~$\Hom_S(F,T(K_S))=0$, hence~$\Ext^2_S(T,F)=0$. This is the endpoint argument of~\cite[Lemma~4.4]{Mai}. Thus~$\Phi(F)$ is concentrated in degree zero.

For~$G\in\FFm$ and~$E\in\TT$, the complexes~$\Phi(G[1])$ and~$\Phi(E)$ have cohomology only in degrees~$-1,0$. Every object of~$\DD$ is an extension of such an~$E$ by such a~$G[1]$, proving the first inclusion. Boundedness gives~$D_{\DD}^{\le0}\subset D_{\BB}^{\le0}$ and~$D_{\DD}^{\ge0}\subset D_{\BB}^{\ge-1}$. Taking orthogonals and shifting gives~$D_{\BB}^{\ge0}\subset D_{\DD}^{\ge0}$ and~$D_{\BB}^{\le0}\subset D_{\DD}^{\le1}$, proving the second inclusion.

The weight of this extension is~$w(E)-w(G)$. Every nonzero~$E\in\TT$ has strictly positive weight, while~$w(G)\le0$ by additivity along the filtration. Equality for the extension forces~$E=0$ and every factor of~$G$ to have reduced polynomial~$p$. This is precisely the asserted equality case.
\end{proof}

We can now find the part of a module that obstructs semistability by truncating it in~$\DD$. The same truncation places its subobject and quotient in the cohomological degrees needed for the extension calculation in Section~\ref{sec:comparison}.

\begin{lemma}\label{lem:hearts}
For the weight~\eqref{eq:w} in the window~\eqref{eq:window}, let~$\UU\subset\BB$ consist of modules whose nonzero quotients all have positive weight, and~$\VV\subset\BB$ of modules whose subobjects all have nonpositive weight. Then~$(\UU,\VV)$ is a torsion pair. Its objects of weight zero in~$\VV$ are zero and the Gieseker semistable torsion-free sheaves of reduced polynomial~$p$. For~$U\in\UU$, $V\in\VV$ and~$F\in\VV$ of weight zero,
\begin{equation}\label{eq:ext}
 \Ext_R^k(V,U)=\Ext_R^k(V,F)=0\qquad(k\ge2)\,.
\end{equation}
\end{lemma}
\begin{proof}
For~$M\in\BB$, the second inclusion of~\eqref{eq:amplitude} gives the truncation triangle
\begin{equation*}
 H^0_{\DD}(M)\longrightarrow M\longrightarrow H^1_{\DD}(M)[-1]\longrightarrow H^0_{\DD}(M)[1]\,.
\end{equation*}
The first and third terms have possible~$\BB$-degrees~$[-1,0]$ and~$[0,1]$ by the first inclusion. In the long exact cohomology sequence the degree~$-1$ term on the left and the degree~$1$ term on the right therefore vanish. We obtain a short exact sequence in~$\BB$ with subobject in~$\DD\cap\BB$ and quotient in~$\DD[-1]\cap\BB$. Orthogonality in the~$\DD$-structure rules out maps from the first class to the second, so these classes form a torsion pair.

Every nonzero object in the first class has positive weight by Lemma~\ref{lem:commontilt}, since~$\BB\cap\BB[1]=0$. The second class has nonpositive weight, with equality exactly for the claimed sheaves and zero. The first class is closed under quotients and the second under subobjects. Conversely, a nonzero term~$H^1_{\DD}(M)[-1]$ in the truncation sequence rules out membership of~$M$ in~$\UU$, and a nonzero~$H^0_{\DD}(M)$ rules out membership in~$\VV$. Hence the two classes are~$\UU$ and~$\VV$.

To prove~\eqref{eq:ext}, write~$H^j$ for coherent cohomology. The object~$U$ has degrees~$[-1,0]$ with~$H^0(U)\in\TT$, and~$V$ has degrees~$[0,1]$ with~$H^0(V)\in\FFm$. For~$L'=U$ or~$F$, the equivalence and Serre duality give
\begin{equation*}
 \Ext_R^k(V,L')^*=\Hom_{D^b(S)}(L',V(K_S)[2-k])\,.
\end{equation*}
For~$k>2$ the source has degrees at most zero and the target has strictly positive degrees. For~${k=2}$ truncation identifies the right side with~$\Hom_S(H^0(L'),H^0(V)(K_S))$. Twisting by~$K_S=-H$ translates the reduced polynomial by~$m\mapsto m-1$, preserving its order and decreasing its slope. All factors of the torsion-free target thus lie strictly below~$p$, whereas the source modulo torsion has factors at or above~$p$. This proves the vanishing.
\end{proof}

\subsection{Families}
For the DT series we need the identification with sheaves over a base, including the automorphisms of each family. Write~$\MM_R^{\rm ss}(a,\eta)$ for the stack of~$\eta$-semistable~$R$-modules of dimension~$a$ with~$\eta(a)=0$. A family of modules consists of vector bundles at the vertices and maps along the arrows satisfying the relations, with semistability tested on geometric fibers.

\begin{proposition}\label{prop:heartfamilies}
Let~$v$ have positive rank and~$p(v)=p$ in~\eqref{eq:window}. If~$\MM_S(v)$ is nonempty then~$d(v)\ge0$ componentwise. For~$d(v)\ge0$ the functor~$\Phi$ induces an isomorphism of stacks preserving the stable loci,
\begin{equation*}
 \MM_S(v)\xrightarrow{\sim}\MM_R^{\rm ss}(d(v),\eta)\,.
\end{equation*}
\end{proposition}
\begin{proof}
First consider a geometric point. Lemma~\ref{lem:hearts} identifies the semistable objects and gives the dimension assertion. For such a sheaf~$F$ it is~$F[1]$ that lies in~$\DD$, while~$F$ itself lies in~$\BB$. Short exact sequences of semistable objects coincide in~$\Coh(S)$ and~$\BB$, since in either heart they are precisely the triangles with these terms in the given order.

A weight-zero submodule of a semistable module is semistable, as is the quotient, by taking inverse images. The same holds for a subsheaf of the same reduced polynomial. Any torsion in the quotient would lift to a subsheaf of strictly positive weight in the original sheaf. In~$\Coh(S)$ and~$\BB$ stability is therefore simplicity in this common category.

We give the relative functors to make the passage to stacks explicit, following~\cite[\S2.7]{Mai}. It suffices to construct the isomorphisms and their descent data on finite type atlases and their relations, since both stacks are of finite type for fixed class. For a base~$Z$ of finite type over~$\CC$ let~$\rho\colon S\times Z\to Z$ be the projection, $T_Z$ the pullback of~$T$ and~$R_Z=R\otimes_\CC\OO_Z$. On a flat family~$\mathcal E$ in~$\MM_S(v)$ and a family~$\mathcal M$ of semistable modules in vertex bundles the functors are
\begin{align*}
 \Phi_Z(\mathcal E)&=\mathbf R\rho_*(T_Z^\vee\otimes\mathcal E)[1]\,,\\
 \Psi_Z(\mathcal M)&=T_Z\otimes_{\rho^*R_Z}^{\mathbf L}\rho^*\mathcal M[-1]\,.
\end{align*}
The right action on~$T_Z$ comes from~$R=\End_S(T)^{\rm op}$. Locally on an affine base, a finite affine cover of~$S$ gives a bounded \v{C}ech complex of flat base modules for the first functor. Its cohomology is coherent by properness. For the second, resolve~$\mathcal M$ by the normalized bar resolution over the vertex algebra~$\prod_i\OO_Z$. The augmentation is the quotient by the ideal of positive-length paths. Its term in degree~$-n$ uses~$n$ composable positive-length paths, so it vanishes for~$n\ge |Q_0|$ by the ordering of~$Q'$. The remaining terms are locally sums of vertex projectives tensored with bundles. Thus both functors give relatively perfect complexes and commute with derived base change.

On every geometric fiber both outputs are concentrated in degree zero by Lemma~\ref{lem:hearts}. For~$\Phi_Z$ a local finite free representative exists since the complex over the base has coherent cohomology and finite Tor amplitude. Splitting off pairs of free summands joined by a unit entry leaves only degree zero, as one sees on the residue field. For~$\Psi_Z$ the shifted bar complex is locally free on~$S\times Z$ with top degree one. Its last differential is surjective by Nakayama's lemma, so we split off that degree locally. The remaining complex has terms finite over the local ring of the product and flat over the local ring of the base and is exact in negative degrees after reduction to a fiber. The local flatness criterion~\cite[Tag~00MI]{Stacks} therefore gives a sheaf flat over~$Z$ in degree zero. The adjunction unit and counit are isomorphisms on fibers by~\eqref{eq:charge}. Their cones vanish by derived Nakayama, so the functors are inverse on families as well.
\end{proof}

\section{The potential and the sheaf factor}\label{sec:comparison}
Restoring the cut arrows could destroy the submodule that detects instability. A second issue remains even if the moduli stacks agree, since~\eqref{eq:quiverstack} counts with a potential. The same linear map settles both questions. Its surjectivity forces the cut arrows to vanish in semistable families and determines the dimension of the space of extensions in each of two filtration steps.

\subsection{Restoring the arrows}

Keep the row, line bundle and pair~$p$ of Section~\ref{sec:hearts}, with~\eqref{eq:window} and weight~\eqref{eq:w}. Write~$Y$ for the matrices of the surviving arrows and~$Z_c$ for the matrix of a cut arrow~$c\colon j\to i$. Set~$Z=(Z_c)_{c\in I}$. Put~$\rho_c(Y)=(\partial_c W)(Y)$, a map from vertex~$i$ to vertex~$j$, and let~$\rho(Y)$ denote the tuple of these relations. Each cyclic monomial contains exactly one cut arrow. Rotating it inside the trace gives
\begin{equation}\label{eq:cuttrace}
 \operatorname{Tr} W(Y,Z)=\sum_{c\in I}\operatorname{Tr}\big(Z_c\,\rho_c(Y)\big)\,.
\end{equation}
The trace pairing between opposite matrix spaces is perfect. Varying a matrix in each occurrence of its arrow and rotating the trace pairs the variation with the cyclic derivative. Thus the Jacobian equations are precisely the vanishing of the differential in every arrow direction. Varying the cut matrices gives~$\rho(Y)=0$. This proves that every~$J$-module restricts to an~$R$-module. If all~$Z_c=0$, the remaining derivatives vanish automatically, as required for the zero-cut lift.

Consider an extension of~$R$-modules with submodule~$M$ and quotient~$N'$. Choose splittings at the vertices, with~$M$ first. For each surviving arrow~$\alpha$ the matrix has the form
\begin{equation*}
 Y_\alpha=\begin{pmatrix} M_\alpha&\xi_\alpha\\0&N'_\alpha\end{pmatrix}\,.
\end{equation*}
The three relevant spaces are
\begin{align*}
 C^0&=\bigoplus_{i\in Q_0}\Hom_\CC(N'_i,M_i)\,,\\
 C^1&=\bigoplus_{\alpha\colon i\to j\ {\rm in}\ Q'}\Hom_\CC(N'_i,M_j)\,,\\
 C^2&=\bigoplus_{c\colon j\to i\ {\rm in}\ I}\Hom_\CC(N'_i,M_j)\,.
\end{align*}
For arbitrary~$\xi\in C^1$ the upper right blocks of~$\rho(Y)$ define a map~$\partial_{N',M}\colon C^1\to C^2$. It is linear since each term in such a block uses exactly one~$\xi_\alpha$. In particular, varying~$\xi$ gives this same map at every extension with the given diagonal blocks.

\begin{lemma}\label{lem:relationdiff}
Suppose that the~$R$-modules~$N'$ and~$M$ satisfy~$\Ext_R^k(N',M)=0$ in all degrees~${k\ge2}$. Then~$\partial_{N',M}$ is surjective. For~$N'=M$ this map is the full differential of~$\rho$ at~$M$.
\end{lemma}
\begin{proof}
Changing the splitting by~$u\in C^0$ adds to~$\xi$ the tuple~$(M_\alpha u_i-u_jN'_\alpha)_{\alpha\colon i\to j}$. This defines the first map of the complex
\begin{equation*}
 C^0\longrightarrow C^1\xrightarrow{\partial_{N',M}} C^2\,.
\end{equation*}
The kernel of the first map is~$\Hom_R(N',M)$. The middle cohomology is~$\Ext_R^1(N',M)$, since the relations hold exactly on~$\ker\partial_{N',M}$ and changing splittings accounts for all isomorphisms inducing the identity on both ends. The Baer sum pulls back the direct sum along the diagonal of~$N^\prime$ and pushes out along addition on~$M$, so it adds the upper right blocks. By~\eqref{eq:bound} the alternating dimension of the complex is~$\chi_R(\dim N',\dim M)$. Under the vanishing hypothesis the first two cohomology groups already give this alternating dimension, so the cokernel is zero. For equal diagonal blocks the upper right block of each path product sums over replacing one arrow at a time by its variation. This is the differential of that product.
\end{proof}

\begin{proposition}\label{prop:zerocut}
For the cut in Table~\ref{tab:cut} and weight~\eqref{eq:w} satisfying~\eqref{eq:window}, restriction and zero-cut lift give inverse isomorphisms in each dimension vector of weight zero between the stacks of~$\eta$-semistable~$J$-modules and~$\eta$-semistable~$R$-modules. They preserve stability.
\end{proposition}
\begin{proof}
Let an~$\eta$-semistable~$J$-module of weight zero have restriction~$M'$ to~$R$. Take the torsion sequence~$0\to U\to M'\to V\to0$ of Lemma~\ref{lem:hearts}. We first show that the cut arrows preserve~$U$. In splittings with~$U$ first, vary only the upper right blocks of the surviving arrows. For~$c\colon j\to i$ let~$Z_c^{21}\colon U_j\to V_i$ be the lower left block of the cut matrix. By~\eqref{eq:cuttrace} the Jacobian equations give
\begin{equation*}
 \sum_{c\in I}\operatorname{Tr}\big(Z_c^{21}(\partial_{V,U}\xi)_c\big)=0
 \qquad(\xi\in C^1)\,.
\end{equation*}
By~\eqref{eq:ext} and Lemma~\ref{lem:relationdiff} the tuple~$\partial_{V,U}\xi$ ranges over all of~$C^2$. Thus every~$Z_c^{21}$ vanishes. Now~$U$ is a~$J$-submodule and would have positive weight if nonzero. Semistability forces~$U=0$.

It follows that~$M'$ is an object~$F\in\VV$ of weight zero. Applying~\eqref{eq:ext} with~$V=F$ shows that~$\partial_{F,F}$ is surjective. This time we may vary all surviving arrows. The differential of~\eqref{eq:cuttrace} pairs the entire tuple of cut matrices with the image of~$\partial_{F,F}$, forcing every~$Z_c=0$. Conversely a zero-cut lift has exactly the same submodules as its restriction, so both semistability and stability agree.

For a family of semistable~$J$-modules, the full differential of~$\rho$ is a map of vector bundles surjective on each geometric fiber by the preceding argument. It is therefore locally split surjective. Its dual is injective and the Jacobian equations put the tuple~$(Z_c)_c$ in the kernel of this dual. Thus the cut matrices vanish even over a nonreduced base. Restriction and zero-cut lift are inverse on families and on their isomorphisms.
\end{proof}

\subsection{Counting the filtration}
We adapt the argument of Mozgovoy~\cite[Lemma~5.5, Theorem~8.8]{Surf}. Dimensional reduction gives the series at trivial stability. We need only three factors, grouped by sign, to isolate the sheaf series. Consequently~\eqref{eq:ext} suffices at the two steps where extensions enter.

We impose stability only after integrating over the full space of arrow matrices. To specify the filtration used for this step we refine the torsion pair of Lemma~\ref{lem:hearts} on its nonpositive side.

Write~$\VV_0$ for the objects of weight zero in~$\VV$ and~$\VV_-$ for modules all of whose nonzero submodules have strictly negative weight. We include the zero module in both classes. For any of these classes~$\mathcal C$, including~$\BB$ and~$\UU$, write~$\MM_{\mathcal C}(a)$ for its stack in dimension~$a$ and put
\begin{equation*}
 A_{\mathcal C}=\sum_{a\ge0}t^{\chi_R(a,a)}P(\MM_{\mathcal C}(a))x^a\,.
\end{equation*}
In particular~$\MM_{\BB}(a)=\MM_R(a)$ is the stack of all~$R$-modules of dimension~$a$. The conditions on submodules and quotients are constructible. In each dimension there are finitely many subdimensions to test, and the existence of a submodule of any specified dimension is a closed condition by properness of the product of Grassmannians parametrizing the candidate subspaces.

\begin{lemma}\label{lem:weightflag}
Under~\eqref{eq:window} every~$R$-module has a unique filtration with successive quotients in~$\UU,\VV_0,\VV_-$, in that order starting with the submodule. Zero quotients are allowed.
\end{lemma}
\begin{proof}
Take the torsion sequence of Lemma~\ref{lem:hearts} with quotient~$V\in\VV$. Any two submodules of~$V$ of weight zero have sum and intersection of nonpositive weight. The two weights add to zero, so their sum as submodules has weight zero. The zero submodule is one such submodule. Finite length now gives a largest such submodule~$F$. It belongs to~$\VV_0$, and every nonzero submodule of~$V/F$ has negative weight by taking its inverse image in~$V$. Pulling back~$F$ gives the required filtration.

Conversely, any extension of~$N'\in\VV_-$ by~$F\in\VV_0$ lies in~$\VV$. Indeed each submodule has nonpositive weight by intersecting with~$F$ and projecting to~$N'$, with strict inequality if the image is nonzero. Thus~$F$ is the largest submodule of weight zero. The first step of any proposed filtration must therefore be the torsion sequence, which is unique, and the second is determined by~$F$.
\end{proof}

In the first extension the subobject has weight zero and the quotient lies in~$\VV_-$. In the second the subobject lies in~$\UU$ and the quotient in~$\VV$. These are the two orders in which Lemma~\ref{lem:relationdiff} applies.

\begin{proposition}\label{prop:weightedfactor}
For the chosen cut and the weight~\eqref{eq:w} in~\eqref{eq:window}, the total DT series~\eqref{eq:quiverstack} satisfies
\begin{equation*}
 A=A_{\UU}\circ A_{\VV_0}\circ A_{\VV_-},\qquad
 \mathcal P_\eta(A)=A_{\VV_0}\,.
\end{equation*}
\end{proposition}
\begin{proof}
We compute the total series by the cut formula~\cite[(2.41), (6.1)]{MP}. We then compare the contribution of a filtration with the product of its three diagonal terms. The order of the arguments of~$\chi_R$ will be essential.

In dimension~$a$ the cut matrices form a space of dimension~$m_I(a)=\sum_{(j\to i)\in I}a_i a_j$. Off the locus~$\rho(Y)=0$, the functional in~\eqref{eq:cuttrace} is nonzero. Its zero and one fibers are locally trivial affine bundles of the same rank, as one sees by solving for any cut entry with nonzero coefficient. Their contributions to~\eqref{eq:quiverstack} cancel. On the relation locus the zero fiber contributes~$q^{m_I(a)}$ and the one fiber is empty. Since~$q=t^2$ and~$\chi_R(a,a)=\chi_Q(a,a)+2m_I(a)$ by~\eqref{eq:bound}, division by~$P(G_a)$ gives
\begin{equation}\label{eq:total}
 A=\sum_{a\ge0}t^{\chi_R(a,a)}P(\MM_R(a))x^a=A_{\BB}\,.
\end{equation}

To count the filtration, first form~$V$ by extending~$N'\in\VV_-$ by~$F\in\VV_0$, then extend~$V$ by~$U\in\UU$. In either step denote the submodule dimension by~$a$ and the quotient dimension by~$b$. With the subspaces fixed at the vertices, the allowed upper right blocks of the arrows form the kernel of the relation map of Lemma~\ref{lem:relationdiff}. This map is surjective in both steps by~\eqref{eq:ext}, since~$\VV_-\subset\VV$. The kernel is therefore a vector bundle of rank~$\dim C^1-\dim C^2$ over the spaces of diagonal blocks. The group preserving the subspaces has diagonal part~$G_a\times G_b$ and unipotent radical of dimension~$\dim C^0$. Thus relative to the two quotient stacks of diagonal blocks the extension contributes
\begin{equation*}
 q^{\dim C^1-\dim C^2-\dim C^0}=q^{-\chi_R(b,a)}\,.
\end{equation*}
Equivalently, allowing the subspaces to vary contributes the product of Grassmannians, whose polynomial is~$P(G_{a+b})/(P(G_a)P(G_b)q^{\dim C^0})$, before division by~$P(G_{a+b})$.

Forgetting the filtration preserves the virtual Poincar\'e polynomial. We take underlying reduced varieties when computing~$P$. On fixed vertex spaces the disjoint union of incidence strata over all dimensions of the filtration maps bijectively on geometric points to the representation variety by Lemma~\ref{lem:weightflag}. This constructible bijection is piecewise an isomorphism over~$\CC$. Indeed on an irreducible component of the image, after shrinking to a dense open, the unique dominating piece is generically of degree one by injectivity and characteristic zero. It is an isomorphism on a smaller dense open, and induction treats the complement. Additivity gives the assertion before dividing by the change-of-basis group.

Including the normalization in~\eqref{eq:total}, the extra power of~$t$ in either extension has exponent
\begin{align*}
 \chi_R(a+b,a+b)-\chi_R(a,a)-\chi_R(b,b)-2\chi_R(b,a)
 &=\chi_R(a,b)-\chi_R(b,a)\\
 &=\langle a,b\rangle\,.
\end{align*}
The last equality follows because each cut arrow contributes a symmetric correction to~$\chi_Q$ in~\eqref{eq:bound}. This is exactly the product~$x^a\circ x^b$ of~\eqref{eq:qt}, with submodule first. We obtain~$A_{\VV}=A_{\VV_0}\circ A_{\VV_-}$ and~$A_{\BB}=A_{\UU}\circ A_{\VV}$. The three factors have constant term one and the required signs on all other degrees, so uniqueness in~\eqref{eq:3} identifies the middle factor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Proposition~\ref{prop:zerocut} identifies the semistable~$J$-modules with the zero-cut lifts of semistable~$R$-modules. By Lemma~\ref{lem:hearts} every nonzero module in~$\VV_0$ comes from a sheaf at~$p$ of positive rank. Propositions~\ref{prop:heartfamilies} and~\ref{prop:local} identify its stack in degree~$d(v)$ with~$\MM_X(v)$, preserving the stable locus. Conversely, any sheaf in~$\MM_X(v)$ at~$p$ gives a module of dimension~$d(v)$ by these propositions, so~$d(v)\ge0$.

Proposition~\ref{prop:weightedfactor} gives the entire middle factor. The equivalence~\eqref{eq:charge} identifies~$\chi_R(d(v),d(v))$ with~$\chi_S(v,v)$. Hence the coefficient is~$I_X(v)$ by~\eqref{eq:normal}. Finally,~\eqref{eq:skew} vanishes for every pair of classes of reduced polynomial~$p$, proving commutativity.
\end{proof}

The same pairing determines the sign of the initial weight for the trees. For~$r(v)>0$, $p=p(v)$ and any~$u\in K_{\rm num}(S)$, the skew part of~\eqref{eq:bound} is the skew Euler form of~$Q$, since replacing a deleted arrow by the reverse relation changes only the symmetric part. Thus~\eqref{eq:charge} and~\eqref{eq:skew} give
\begin{equation}\label{eq:opposite}
 \langle d(u),d(v)\rangle
 =r(u)h(v)-r(v)h(u)=-r(v)w_1(u)\,.
\end{equation}
Since~$B=-\langle-,-\rangle$, the initial weight in~\eqref{eq:flowdata} is~$\theta=-B(d(v),-)=r(v)\eta_1$. Thus the leading Gieseker inequality is opposite to the attractor inequality wherever the slope term is nonzero. On its kernel the second coordinate of~\eqref{eq:w} still matters.

\subsection{Why three factors suffice}
In the plane comparison of~\cite[Theorem~8.8]{Surf}, the ordered factorization of the cut series into all rays assumes that the global dimension of the induced stability condition is at most two. For a slicing~$\mathcal P$ this dimension is~\cite[\S3.8, (49)]{Surf}
\begin{equation*}
 \sup\{\phi'-\phi:\Hom(\mathcal P(\phi),\mathcal P(\phi'))\ne0\}\,.
\end{equation*}
Here~$\mathcal P(\phi)$ consists of semistable objects of phase~$\phi$, with shifts increasing phase by one. The following computation tests this hypothesis for a natural central charge on one of our other cuts.

\begin{example}\label{ex:phases}
Take the last row of Table~\ref{tab:cut}, $L=\OO_S$ and a class~$v$ with~$(r,c,e)=(10,-10H+D_1,-100)$. Put~$D=d(v)$ and take~$p=p(v)$. The slope~$-59/10$ lies strictly between~$-6$ and~$-5$. For~$1\le j\le5$ the chain~$B_{j+1}$ has square~$j-2$, degree~$j$, and intersection with~$D_1$ equal to~$-1$ for~$j=1$ and zero otherwise. Equations~\eqref{eq:rr} and~\eqref{eq:opposite} give
\begin{equation*}
 D=(100,111,110,110,110,110),\qquad
 10\eta_1=-B(D,-)=(1,10,9,-1,-10,-9)\,.
\end{equation*}
Use the stability function~$Z(a)=-\eta_1(a)+\sqrt{-1}\,|a|$ on the finite length heart of~$R$-modules. A module is stable for~$Z$ if every proper nonzero submodule has strictly smaller phase. The phase~$\phi(a)=\arg Z(a)/\pi$ for~$a\ne0$ increases with the slope~$\eta_1(a)/|a|$. We evaluate both functions on a module using its dimension vector. Let~$S_1$ be the first simple and let~$M$ have one-dimensional spaces at~$2,3,4,5$ and zero elsewhere. Take~$\mathtt b,\mathtt c,\mathtt d$ to be identities along the chain and all other maps to be zero. This satisfies all three relations. Its proper nonzero submodules are suffixes, with weights~$-1,-11/10,-1/5$. Thus~$M$ is stable and its slope~$1/5$ exceeds the slope~$1/10$ of~$S_1$.

In an extension of~$S_1$ by~$M$ the entries of~$\mathtt a$ and~$\mathtt g$ are free. The relations impose no condition since~$\mathtt h,\mathtt i$ vanish and vertex~$6$ is empty. The supports are disjoint, so splittings at the vertices are unique. Hence
\begin{equation*}
 \dim\Hom_R(S_1,M)=0,\qquad
 \dim\Ext^1_R(S_1,M)=2,\qquad \chi_R(S_1,M)=-2+1=-1
\end{equation*}
by~\eqref{eq:bound}. Degrees zero and one give only~$-2$. Hence~$\Hom(S_1,M[k])\ne0$ for some~$k\ge2$, and~$k+\phi(M)-\phi(S_1)>2$. The strict phase inequalities persist on replacing~$\eta_1$ by~$\eta_1+\epsilon\eta_2$ for sufficiently small~$\epsilon>0$.

This rules out the bound for these central charges. Both modules lie on the positive side, so the computation involves no vanishing required by~\eqref{eq:ext}.
\end{example}

\section{Choosing a window}\label{sec:window}
Theorem~\ref{thm:comparison} holds whenever the interval~\eqref{eq:window} contains the prescribed reduced polynomial. To move the interval we twist the collection, as suggested in~\cite[Remark~4.3]{Mai}. This keeps the algebra fixed and avoids assuming that a twist of the sheaf preserves Gieseker stability.

\begin{lemma}\label{lem:coverage}
For each~$S$ of Section~\ref{sec:local} every positive-rank numerical class lies in some window~\eqref{eq:window} except precisely the classes~$r[\OO(a)]$ on~$\PP^2$ with~$r\ge1$ and~$a\in\ZZ$.
\end{lemma}
\begin{proof}
Write~$p(v)=(\mu,\nu)$. First solve the two slope inequalities up to equality at the lower end. We then use the second coordinate of~$p$ to decide a tie.

Let~$g>0$ generate the degree lattice~$H\cdot\operatorname{Pic}(S)=g\ZZ$ and let~$b=H\cdot D_{o_N}$. The degrees of the~$T_i$ strictly decrease in order~$o$. The slope endpoints of the window in Definition~\ref{def:window} are
\begin{equation}\label{eq:end}
 \lambda=H\cdot c_1(L)-H^2,\qquad \lambda+b\,.
\end{equation}
Indeed the first bundle is~$L$ and the last is~$L(K_S+D_{o_N})$ since~$\sum_i D_i=-K_S$. In~\eqref{eq:end}, the pairs~$(g,b)$ in the order of Table~\ref{tab:cut} are~$(3,3),(2,2),(1,3),(1,2),(1,1)$, since the degrees~$2+D_i^2$ of the boundary divisors generate the lattice. Take~$\lambda=g\lfloor\mu/g\rfloor$ and choose~$L$ of degree~$H^2+\lambda$, which is possible by the definition of~$g$. Then~$\mu<\lambda+b$. Only~$\lambda=\mu$ needs attention.

For Picard rank at least two, choose a nonzero integral class~$F$ perpendicular to~$H$. By the Hodge index theorem~$F^2<0$. Replacing~$L$ by~$L(nF)$ for large~$n$ sends~$\chi(L(K_S+nF))$ to minus infinity, since the leading term in Riemann--Roch is~$n^2 F^2/2$. Hence the lower endpoint becomes strictly smaller as a pair, while the upper one stays strictly larger in slope.

For the plane with~$\mu=3a$ and~$a\in\ZZ$, the lower endpoint line is~$\OO(a)$. If~$\nu>\chi(\OO(a))$ this choice works. If~$\nu<\chi(\OO(a))$, use~$\lambda=\mu-3$ so that~$\OO(a)$ is the upper endpoint line. At equality the class is~$r[\OO(a)]$. In this last case every possible slope interval on the plane has length three and endpoints in~$3\ZZ$. The slope~$3a$ could only be an endpoint, where the corresponding line bundle must be~$\OO(a)$. The equality of constant terms prevents either strict comparison.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Lemma~\ref{lem:coverage} gives the existence assertion. In the window, Theorem~\ref{thm:comparison} embeds the nonempty classes at~$p$ in the nonnegative cone. For a fixed nonnegative target vector there are finitely many decompositions into nonzero nonnegative vectors, since the height bounds the number of terms. Products of these series are coefficientwise finite and cannot contribute to a negative coordinate. Additivity and injectivity of~$d$ identify the decompositions on both sides. Since~$d(ku)=k\,d(u)$, the change of variables also commutes with the substitutions defining~$\Exp$. It therefore preserves both logarithms. Now~\eqref{eq:sheaf} and~\eqref{eq:numeric} give~\eqref{eq:algorithm}.

For~$v=r[\OO(a)]$ on the plane no window is available. We can compute the semistable stack directly.

Twist by~$\OO(-a)$, which preserves the polynomial order on the plane. A stable factor~$E$ then has slope zero and~$\chi(E)=\rk E$. Since~$H^2(E)=0$ by slope, it receives a nonzero map from~$\OO$. Stability at the same reduced polynomial forces~$E\simeq\OO$. All extensions split by~$H^1(\OO)=0$.

For a twisted family~$\mathcal E$ with projection~$\rho$ to its base, every fiber is~$\OO^{\oplus r}$. Cohomology and base change make~$\rho_*\mathcal E$ a rank-$r$ bundle. Evaluation~$\rho^*\rho_*\mathcal E\to\mathcal E$ is an isomorphism on fibers and hence an isomorphism by flatness and Nakayama's lemma. The stack in rank~$r$ is therefore the classifying stack~$B\GL_r$. Write~$u=z^{[\OO(a)]}$. The normalized coefficient~$t^{r^2}/P(\GL_r)$ gives the series~$\Exp(u/s)$ by~\cite[Example~2.7]{MP}. Its two logarithms satisfy
\begin{equation*}
 \Log\Exp(u/s)=u/s,\qquad [u^r]\log\Exp(u/s)=\frac{1}{r\,s(y^r)}\,.
\end{equation*}
This gives the three asserted values.
\end{proof}

\section{From the sheaf factor to the tree formula}\label{sec:treeproof}
The first coordinate of the Gieseker weight has the opposite sign to self-stability. Perturbing the weight on charges may change the semistable objects. Perturbing the weights on labels also distinguishes copies of a charge and separates the walls on the way to self-stability. We first show why the required logarithmic coefficient survives both steps. At a wall, the jump is a quantum integer times two coefficients in smaller degrees. At the end we forget the labels and count their symmetries.

Alexandrov and Pioline proposed the binary expansion~\cite[Conjecture~2]{AP}. We use the perturbation of the starting point proposed in~\cite[Conjecture~4.3, Remark~4.4]{Moz} and proved for quivers in~\cite[Theorems~1.2, 4.24 and~5.6]{AB}. We give the calculation in the quantum torus~\eqref{eq:qt} so that both the nongeneric initial weight and the normalization of the stack factors enter explicitly.

\subsection{Labels and the two endpoint weights}

Throughout this section we fix~$S,X,v,L$ as in Theorem~\ref{thm:tree} and put~$D=d(v)$. The vector~$D$ is nonzero by~\eqref{eq:charge}. We begin with a set~${\Lambda}$ of distinct labels, of which~$d_i(v)$ have color~$i$ and charge~$e_i$. For~$P\subseteq {\Lambda}$ the vector~$a_P$ counts its labels of each color. We use~$B(U,V)=B(a_U,a_V)$ and denote a weight~$\xi$ and its lift by the same letter. On a label~$j$ of color~$i$ the lifted weight is~$\xi_j=\xi(e_i)$. In particular the lift of~$B(a_P,-)$ has sum~$B(P,U)$ on~$U$.

The squarefree construction separates copies of a charge before one perturbs the weight, as in~\cite[\S4.2, Theorem~4.9]{AB}. Our version uses the~$\mathbb Q(y)$-algebra with basis~$X_P$ indexed by subsets of~${\Lambda}$, unit~$X_\varnothing$ and product
\begin{equation*}
 X_U\circ X_V=
 \begin{cases}
 t^{-B(U,V)}X_{U\cup V} & U\cap V=\varnothing\,,\\
 0 & U\cap V\ne\varnothing\,.
 \end{cases}
\end{equation*}
For three disjoint subsets both associations give the same exponent by bilinearity. An overlap makes both products zero. Every product of more than~$|{\Lambda}|$ nonconstant basis elements vanishes, so the ordinary power series logarithm~$\log_\circ$ with this multiplication is finite on series with constant term one. We use~$\log_\circ$ also in the completed quantum torus, where the logarithm is finite in each degree.

For a series~$F$ with constant term one, restriction to~$P$ means discarding the terms~$X_U$ with~$U\not\subseteq P$. This is an algebra homomorphism since a nonzero product contains every label of either factor. For nonempty~$P$ write
\begin{equation*}
 H_P=\{\lambda\in\mathbb R^P:\lambda(P)=0\}\,,\qquad
 c_F(P,\lambda)=s[X_P]\log_\circ\mathcal P_\lambda(F)\qquad(\lambda\in H_P)\,.
\end{equation*}
Here~$\lambda(U)=\sum_{j\in U}\lambda_j$, and the projection~$\mathcal P_\lambda$ acts on the restriction to~$P$. The factorization~\eqref{eq:3} exists and is unique by induction on subset size, just as for the quantum torus. It commutes with further restriction, since every surviving term retains its sign.

\begin{lemma}\label{lem:flowlift}
For a nonnegative integral vector~$a$ put~$a!=\prod_i a_i!$. The linear map from the completed quantum torus~\eqref{eq:qt} to the squarefree algebra defined by
\begin{equation*}
 \sigma_{\Lambda}(x^a)=a!\sum_{\substack{P\subseteq {\Lambda}\\a_P=a}}X_P
\end{equation*}
is a unital algebra homomorphism. Let~$\widetilde A=\sigma_{\Lambda}(A)$ for the total series~\eqref{eq:quiverstack}. If~$\varnothing\ne P\subseteq {\Lambda}$ and a real weight~$\xi$ on the vertex lattice satisfies~$\xi(a_P)=0$, then its lift to~$P$ satisfies
\begin{equation*}
 c_{\widetilde A}(P,\xi)=a_P!\,s[x^{a_P}]\log_\circ\mathcal P_\xi(A)\,.
\end{equation*}
\end{lemma}
\begin{proof}
The sum vanishes outside~$0\le a\le D$, so the map is defined on completed series. For~$a_P=a+b$, the number of ordered decompositions~$P=U\sqcup V$ with~$a_U=a$ and~$a_V=b$ is~$\prod_i\binom{a_i+b_i}{a_i}$. Multiplication by~$a!b!$ gives~$(a+b)!$, and every decomposition contributes the same twist~$t^{-B(a,b)}$ as in~\eqref{eq:qt}. This proves multiplicativity. The empty set gives the unit. Each surviving subset has the sign of its charge under the lifted weight. Hence the image of the three factors is the three-factor decomposition for the lift. Applying the ordinary logarithm and restricting to~$P$ gives the coefficient identity.
\end{proof}

A weight~$\xi\in H_P$ \emph{refines}~$\lambda\in H_P$ if~$\xi(U)$ has the sign of~$\lambda(U)$ whenever~$U\subseteq P$ and~$\lambda(U)\ne0$. The next lemma isolates the reason why resolving a tie can change the middle factor while leaving a particular coefficient of its logarithm fixed.

At self-stability Mozgovoy projects the zero-weight Lie algebra to the ray of the charge~\cite[Remark~3.3, Theorem~3.4]{Moz}. A bracket contributing on that ray has zero pairing. The opposite weight has the same kernel. We use the corresponding trace calculation on labelled subsets, so that the two refinements can be compared even when equal charges receive distinct perturbations.

\begin{lemma}\label{lem:flowrefine}
Let~$\varnothing\ne P\subseteq {\Lambda}$, let~$F$ have constant term one and let~$\xi$ refine~$\lambda$ in~$H_P$. Write~$C=\mathcal P_\lambda(F)$ on~$P$. Then~$\mathcal P_\xi(F)=\mathcal P_\xi(C)$. If every nonempty proper~$U\subset P$ with~$\lambda(U)=0$ satisfies~$B(U,P\setminus U)=0$, then
\begin{equation*}
 c_F(P,\xi)=c_F(P,\lambda)\,.
\end{equation*}
\end{lemma}
\begin{proof}
We factor only the terms of old weight zero. Write~$F=F_+\circ C\circ F_-$ at~$\lambda$ and~$C=C_+\circ C_0\circ C_-$ at~$\xi$. The latter calculation stays in the subalgebra of~$\lambda$-weight zero by additivity of~$\lambda$. The old outer factors retain their strict signs, so
\begin{equation*}
 F=(F_+\circ C_+)\circ C_0\circ(C_-\circ F_-)
\end{equation*}
is the factorization at~$\xi$. This gives the first assertion.

In the old zero-weight subalgebra, extraction of~$[X_P]$ is a trace under the pairing hypothesis. Indeed a commutator can contribute only from complementary subsets, and their two twists coincide. Consequently~$[X_P]\log_\circ$ is additive on products of series with constant term one in that subalgebra. To see this directly, for a polynomial family~$G(u)$ of such series, cyclic permutation in the finite logarithm gives
\begin{equation*}
 \frac{d}{du}[X_P]\log_\circ G(u)=[X_P]\bigl(G(u)^{-1}\circ G'(u)\bigr)\,.
\end{equation*}
For a product the right side splits into the sum for the two factors by cyclic permutation again. Interpolating each factor linearly from one proves additivity. In~$\log_\circ C_+$ and~$\log_\circ C_-$ all terms retain strict~$\xi$-sign, whereas~$\xi(P)=0$. Thus only~$\log_\circ C_0$ contributes in degree~$P$.
\end{proof}

For either sign of~$B(a_P,-)$ the pairing hypothesis holds, since~$B(P,U)=-B(U,P\setminus U)$. The two signs have different geometric roles. The negative sign at the root gives the sheaf coefficient, while the positive sign on any subset gives the rational attractor coefficient.

\begin{proposition}\label{prop:flowends}
For every refinement~$\lambda\in H_{\Lambda}$ of~$-B(D,-)$ and every nonempty~$P\subseteq {\Lambda}$, one has
\begin{align}
 c_{\widetilde A}({\Lambda},\lambda)&=D!\,\overline\Omega_X(v;y)\,,\label{eq:root}\\
 c_{\widetilde A}(P,B(a_P,-))&=a_P!\,\overline\Omega_*(a_P;y)\,.\label{eq:terminal}
\end{align}
\end{proposition}
\begin{proof}
By~\eqref{eq:opposite}, $-B(D,-)=r(v)\eta_1$ with~$r(v)>0$. On the finite box~$[0,D]$ a sufficiently small positive multiple of~$\eta_2$ added to~$\eta_1$ realizes all signs and zeros of the Gieseker pair~\eqref{eq:w}. Its lift to~${\Lambda}$ and~$\lambda$ are both refinements of~$-B(D,-)$. Lemma~\ref{lem:flowrefine} compares each of them with this same weight. At the Gieseker pair, Lemma~\ref{lem:flowlift} and Theorem~\ref{thm:comparison} identify the coefficient with~$D!$ times the normalized logarithm in~\eqref{eq:sheaf}. This logarithm includes every decomposition at the given reduced polynomial, even when the summands are nonproportional.

For~$P$ the lift of the generic attractor weight~$\eta_{a_P}$ of~\eqref{eq:star} refines~$B(a_P,-)=\langle -,a_P\rangle$. Applying the same two lemmas and the ray definition~\eqref{eq:weightinv} proves~\eqref{eq:terminal}. This step uses only quiver invariants. No rank condition on~$d^{-1}(a_P)$ enters it.
\end{proof}

\subsection{The change at a single crossing}

For a nonempty subset~$P$ with incoming weight~$\lambda\in H_P$ we follow the ray
\begin{equation*}
 \lambda_z=\lambda+zB(a_P,-)\,,\qquad z\ge0\,.
\end{equation*}
For an unordered split~$P=U\sqcup V$ into nonempty subsets, put~$m=B(U,V)$. Then~$\lambda_z(U)=\lambda(U)-zm$ and~$\lambda_z(V)=-\lambda_z(U)$. If~$\lambda(U)\ne0$, a crossing occurs precisely when~$m\lambda(U)>0$. At the crossing time~$z_0=\lambda(U)/m$ the weight~$\lambda'=\lambda_{z_0}$ is the update~\eqref{eq:flowstep}, as in~\cite[(2.8)--(2.9)]{AB}. A zero pairing gives constant subset sums and requires no division.

To compute one crossing at a time we need to separate the crossing times on every ray that can arise in the recursion. We call~$\lambda\in H_P$ \emph{generic for the recursion} if it passes the following tests at~$P$ and after every sequence of updates and restrictions to children along splits of nonzero pairing. All nonempty proper subset sums must be nonzero, and the ratios~$\lambda(U)/B(U,V)$ for distinct unordered splits with nonzero pairing must be distinct. We impose these tests even on sequences for which a split would fail the sign condition.

\begin{lemma}\label{lem:flowgeneric}
For any finite nonempty list of charges in~$\ZZ_{\ge0}^{Q_0}$, the weights failing these tests lie in a finite union of proper linear hyperplanes in the space of weights of sum zero. In particular the perturbation~\eqref{eq:liftweight} of~$-B(D,-)$ on a list of total charge~$D$ is generic for the recursion for all sufficiently small~$\epsilon>0$.
\end{lemma}
\begin{proof}
On~$H_P$ a proper nonempty subset sum is a nonzero linear form. Two such forms are proportional only for equal or complementary subsets. Indeed, modulo the constant vectors their indicator vectors would be proportional, so they would have the same two level sets up to exchange. It follows that a zero subset sum or an equality of ratios for distinct unordered splits defines a proper hyperplane.

For a split with~$m\ne0$, the linear map~$H_P\to H_U$ sending~$\lambda$ to~$\lambda'|_U$ is onto. Every weight in~$H_U$ extends by zero on~$V$, and the update fixes this extension because its sum on~$U$ is zero. Exchanging the children proves surjectivity for~$V$ too. Composing these maps therefore pulls each exceptional hyperplane back to a proper hyperplane in the initial space. There are finitely many sequences of splits because the number of labels decreases at each restriction.

For a list of size~$b$, the coefficient vectors of~$\epsilon,\ldots,\epsilon^b$ in~\eqref{eq:liftweight} are the coordinate vectors with their means subtracted. They span the space of weights of sum zero. Each excluded linear form thus gives a nonzero polynomial in~$\epsilon$, and all avoid zero for sufficiently small positive~$\epsilon$. A singleton requires no tests.
\end{proof}

It remains to compute the coefficient at one of the separated crossings. The only nonempty subsets of weight zero there are the two children and their union. The order of the children reverses across the wall.

\begin{lemma}\label{lem:flowcross}
Let~$F$ have constant term one and let~$\lambda\in H_P$ be generic for the recursion. Suppose the ray crosses the wall for~$P=U\sqcup V$ at~$z_0>0$. Write~$\lambda'=\lambda_{z_0}$ and let~$\lambda^-,\lambda^+$ be the weights just before and just after the crossing. Then
\begin{equation*}
 c_F(P,\lambda^-)-c_F(P,\lambda^+)
 =[|B(U,V)|]_t\,c_F(U,\lambda'|_U)c_F(V,\lambda'|_V)\,.
\end{equation*}
\end{lemma}
\begin{proof}
We compare the two factorizations of the same wall series. After exchanging~$U,V$ if necessary, $m=B(U,V)>0$. The only nonempty zero subsets at the wall are~$U,V,P$ by genericity. Both neighboring weights refine~$\lambda'$, so Lemma~\ref{lem:flowrefine} reduces both projections to the factorization of~$C=\mathcal P_{\lambda'}(F)$ on~$P$.

Set~$E_R=X_R/s$ for nonempty~$R\subseteq P$, $u=c_F(U,\lambda'|_U)$ and~$w=c_F(V,\lambda'|_V)$. The restriction of~$C$ to~$U$ equals~$1+uE_U$, since~$U$ has no proper nonempty zero subset and~$E_U^2=0$. On~$V$ it equals~$1+wE_V$ for the same reason. Writing~$c^\pm=c_F(P,\lambda^\pm)$, the only possible nonconstant term of either neighboring middle factor is~$c^\pm E_P$. Since~$\lambda_z(U)$ changes from positive to negative, the two products are
\begin{align*}
 C&=(1+uE_U)\circ(1+c^-E_P)\circ(1+wE_V)\\
  &=(1+wE_V)\circ(1+c^+E_P)\circ(1+uE_U)\,.
\end{align*}
The element~$E_P$ kills every nonconstant term on~$P$. The order of the two remaining factors matters because
\begin{equation*}
 E_U\circ E_V-E_V\circ E_U
 =\frac{t^{-m}-t^m}{s}E_P=-[m]_t E_P\,.
\end{equation*}
Comparing the coefficients of~$E_P$ gives~$c^- - c^+=[m]_tuw$. Taking the absolute value of the pairing removes the choice of order.
\end{proof}

We can now sum the jumps without computing the series in any intermediate chamber. Fix a series~$F$ with constant term one. For every nonempty~$P$ put~$h_P=c_F(P,B(a_P,-))$. In the next display~$\lambda'$ depends on the split, and in a child coefficient it denotes the restriction to that child.

\begin{proposition}\label{prop:flowrec}
Let~$F$ have constant term one and let~$\lambda\in H_P$ be generic for the recursion on a nonempty~$P\subseteq {\Lambda}$. Then
\begin{equation}\label{eq:jump}
 c_F(P,\lambda)=h_P+
 \sum_{\substack{\{U,V\}:\ U\sqcup V=P\\ B(U,V)\lambda(U)>0}}
 [|B(U,V)|]_t\,c_F(U,\lambda')c_F(V,\lambda')\,.
\end{equation}
The sum uses each unordered split into nonempty subsets once.
\end{proposition}
\begin{proof}
The three factors are constant as long as all subset signs stay fixed, by uniqueness in~\eqref{eq:3}. For large~$z$ every strict sign of~$B(a_P,-)$ is preserved by~$\lambda_z$, so Lemma~\ref{lem:flowrefine} gives the final coefficient~$h_P$. This includes a constant ray. The difference between the initial and final coefficients is the sum of the jumps of Lemma~\ref{lem:flowcross} at the positive times~$\lambda(U)/B(U,V)$. Each retained split gives a single time because exchanging the two subsets negates both numerator and denominator.
\end{proof}

\subsection{From labelled subsets to vertex partitions}

Each time we take the summand~$h_P$ of~\eqref{eq:jump}, the recursion stops on the subset~$P$. The terminal subsets partition~${\Lambda}$. Distinct partitions may give the same monomial after evaluation on~$\widetilde A$. To establish independence of the perturbation separately for each partition, we first make the terminal coefficients independent variables.

\begin{proposition}\label{prop:flowpartition}
Let~$\lambda\in H_{\Lambda}$ be a refinement of~$-B(D,-)$ generic for the recursion, and let~$F$ have constant term one. Then
\begin{equation*}
 c_F({\Lambda},\lambda)=
 \sum_{{\mathfrak p}}T\bigl((a_R)_{R\in{\mathfrak p}}\bigr)\prod_{R\in{\mathfrak p}}h_R\,,
\end{equation*}
where~${\mathfrak p}$ runs over set partitions of~${\Lambda}$ into nonempty blocks. For each~${\mathfrak p}$, the tree sum of Definition~\ref{def:trees} on its block charges is independent of their order and of the sufficiently small generic perturbation on the blocks.
\end{proposition}
\begin{proof}
First we realize the~$h_R$ as independent indeterminates in a polynomial ring over~$\mathbb Q(y)$. For every nonempty~$R\subseteq {\Lambda}$, the coefficient~$h_R$ equals~$s[X_R]F$ plus a polynomial in the coefficients of~$F$ on proper subsets of~$R$. Indeed~$R$ has weight zero under~$B(a_R,-)$, so~$[X_R]F$ enters the middle factor once and linearly. Every product of two or more nonconstant terms in the factorization or logarithm uses only proper subsets. Since~$s$ is invertible, increasing subset size gives a unique~$F$ over the polynomial ring with the prescribed terminal coefficients.

For this series, Lemma~\ref{lem:flowrefine} makes~$c_F({\Lambda},\lambda)$ independent of the refinement. Proposition~\ref{prop:flowrec} expands it into monomials~$\prod_{R\in{\mathfrak p}}h_R$, distinct for distinct partitions. Therefore the coefficient of each monomial is separately independent of the generic refinement.

Fix~${\mathfrak p}$. Exactly the trees whose terminal subsets are its blocks contribute to this coefficient. At every split the children are unions of whole blocks. For a block~$R$ at such a split, summing~\eqref{eq:flowstep} over its labels gives
\begin{equation*}
 \lambda'(R)=\lambda(R)+\frac{\lambda(U)}{B(U,V)}B(a_P,a_R)\,.
\end{equation*}
This is the update on the list of block charges, with the same split test and factor. Every sequence of block splits lifts to a sequence of label splits into unions of blocks, so genericity on labels implies all the required tests on blocks. Thus the coefficient is the tree sum for the induced block weights. The one-block partition has coefficient one.

Conversely a sufficiently small generic change of the starting weights on blocks can be distributed equally among the labels of each block. The resulting label weight still has total zero and preserves every strict sign of~$-B(D,-)$. A further arbitrarily small change within~$H_{\Lambda}$ avoids the exceptional hyperplanes of Lemma~\ref{lem:flowgeneric} while retaining the finitely many strict tests on blocks, including those after updates. Hence every such block calculation gives the same coefficient. Relabelling the blocks carries the trees and their factors bijectively to those for the permuted weights. Independence of the perturbation then allows the powers in~\eqref{eq:liftweight} to be assigned in any order. Specializing the indeterminates to the terminal values of the given~$F$ proves the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree}]
On the unit labels the perturbation~\eqref{eq:liftweight} refines~$-B(D,-)$ and is generic by Lemma~\ref{lem:flowgeneric}. Applying Proposition~\ref{prop:flowpartition} to~$\widetilde A$ and using Proposition~\ref{prop:flowends} gives
\begin{equation*}
 D!\,\overline\Omega_X(v;y)
 =\sum_{\mathfrak p} T\bigl((a_R)_{R\in{\mathfrak p}}\bigr)
 \prod_{R\in{\mathfrak p}}\bigl(a_R!\,\overline\Omega_*(a_R;y)\bigr)\,.
\end{equation*}
By Xing's formula~\cite[Theorem~1.1]{Xing} and the divisor relation~\eqref{eq:attractorray}, a block with nonzero terminal value has charge~$k e_i$ or~$k\delta$ for some~$k\ge1$. A diagonal block pairs to zero with its sibling, so it cannot occur in a contributing split. It cannot be the whole target either, since~$d([\OO_x])=-\delta$ for a point~$x\in S$ and~$r(v)>0$.

The remaining blocks are monochromatic. A block of color~$i$ and size~$k$ contributes~$k!\,l_k(y)$ by~\eqref{eq:terminal}. If there are~$n_{ik}$ such blocks, then~$\sum_{k\ge1}k n_{ik}=d_i(v)$ for each~$i$. Ordering the labels of each color and dividing out the order within each block and the permutations of equal-sized blocks of that color gives
\begin{equation*}
 \frac{D!}{\prod_{i,k}(k!)^{n_{ik}}n_{ik}!}
\end{equation*}
set partitions of this type. All have the same tree sum by Proposition~\ref{prop:flowpartition}. The internal factorials cancel those from the terminal coefficients, and~$D!$ cancels the factor at the root in~\eqref{eq:root}. This gives~\eqref{eq:trees}.

For the inversion, each quotient class~$v/k$ has the same reduced polynomial and has charge~$D/k$ by~\eqref{eq:charge}. The identity~$l_j(y)l_k(y^j)=l_{jk}(y)$ reduces the coefficient for a divisor~$n$ after substitution in~\eqref{eq:mob} to~$l_n(y)\sum_{k\mid n}\mu_{\rm ar}(k)$. Only~$n=1$ survives. This proves the inversion of~\eqref{eq:cover}, with~$t$ sent to~$-y^k$ under~$y\mapsto y^k$.

Finally~$l_k(y)$ tends to~$1/k^2$ as~$y\to1$. For~$m>0$, the sum~$[m]_t=\sum_{j=0}^{m-1}t^{m-1-2j}$ tends to~$(-1)^{m-1}m$. All sums are finite, so specializing~\eqref{eq:trees} term by term and using~\eqref{eq:numeric} gives the asserted numerical formula.
\end{proof}

\section{The limits of the comparison}\label{sec:lower}
Positive rank makes the root weight a multiple of the slope test. If~$H=-K_S$ is ample, twisting by~$-H$ decreases the reduced polynomial in positive dimension. For points the polynomial is constant. For the five surfaces in Section~\ref{sec:local}, rank zero still permits direct comparisons for points and certain curves. On a weak del Pezzo surface we will see an entire affine line of sheaves moving off the zero section.

We continue to impose proper support. For a pure one-dimensional sheaf~$\mathcal E$ on~$X$ let~$\beta$ be the cycle class of~$\pi_*\mathcal E$ and put~$\chi(\mathcal E)=\chi(S,\pi_*\mathcal E)$. For an ample divisor~$A$ on~$S$ we use the monic reduced polynomial~$m+\chi(\mathcal E)/(A\cdot\beta)$ and the subobject inequality of Definition~\ref{def:gieseker}. The reduced polynomial of a nonzero sheaf of dimension zero is one. We take~$A=H$ on the five smooth toric del Pezzo surfaces.

\subsection{The diagonal}
The skew form removes diagonal leaves from the positive-rank formula. The diagonal itself counts a different class of objects. Every length~$n$ sheaf on~$X$ is semistable, and the canonical field on its pushforward need not vanish.

\begin{proposition}\label{prop:diagonal}
For~$S$ in Section~\ref{sec:local} and~$X=\Tot(K_S)$ write~$\Coh^n(S)$ and~$\Coh^n(X)$ for the stacks of length~$n$ sheaves. Let~$T$ be a formal variable recording length. Define~$[T^n]Z_S(T)$ to be the compactly supported weight series of the normalized DT complex on~$\Coh^n(X)$ with the cotangent orientation. We take alternating sums in each weight as in Section~\ref{sec:local}, expanding rational functions at infinity in~$\mathbb Q((y^{-1}))$. Then
\begin{equation}\label{eq:zero}
 Z_S(T)=\sum_{n\ge0}P(\Coh^n(S))T^n
       =\Exp\left(\frac{P(S)}{q-1}\frac{T}{1-T}\right)\,.
\end{equation}

For each~$n\ge1$, $s[T^n]\Log Z_S=-P(S)/y=\Omega_*(n\delta;y)$.
\end{proposition}
\begin{proof}
We first integrate along the fibers of the shifted cotangent projection. We can then separate the supports of the resulting surface sheaves.

For the first equality with the threefold series we apply~\cite[Theorem~5.1]{Kin} to the open substack of sheaves of fixed length. The derived surface stack is quasi-smooth since~$\Ext^{>2}=0$, of virtual dimension zero since the Euler pairing of point classes vanishes. Pushforward preserves length since~$\pi$ is finite on the support. Write~$\rho:\Coh^n(X)\to\Coh^n(S)$ for the induced projection and~$\varphi$ for the normalized DT complex on~$\Coh^n(X)$. Dimensional reduction gives~$\rho_*\varphi\simeq\mathbb D\mathbb Q$, with~$\mathbb D$ the Verdier dual and no Tate shift in virtual dimension zero~\cite[(6.2.1.4)]{Sym}. The normalized complex is Verdier self-dual on critical charts~\cite[(5.2.2.2), (6.2.1.1)]{Sym}. These dualities are compatible with the chart identifications~\cite[Theorem~6.9]{BBDJS} and descend along smooth atlases as in~\cite[Theorem~4.8]{BBBJ} and~\cite[\S6.2.1]{Sym}. Thus~$\rho_!\varphi\simeq\mathbb Q$, as required for compact supports.

We explain why the resulting weight series agrees with the quotient convention for~$P$. On these finite-type stacks with affine stabilizers, compactly supported cohomology of the constant sheaf vanishes in sufficiently high degrees and has weights at most the cohomological degree, by duality and~\cite[\S5.1.1]{Sym}. Thus each weight involves only finitely many degrees. The bundle of global sections of the universal length~$n$ sheaf on the surface stack has rank~$n$. Its frame bundle~$Y$ is an open subscheme of~$\operatorname{Quot}_S(\OO_S^n,n)$, the scheme of length~$n$ quotients~\cite[\S2.2]{FR}. We use its reduction to compute~$P(Y)$. After choosing~$j$ independent vectors, choosing the next one removes their rank-$j$ span from the rank-$n$ bundle. By additivity and the vector bundle formula this multiplies the series by~$q^n-q^j$. The product for~$0\le j<n$ is~$P(\mathrm{GL}_n)$. Hence the required coefficient is~$P(Y)/P(\mathrm{GL}_n)=P(\Coh^n(S))$.

For the second equality use the support decomposition and Feit--Fine product~\cite[Remark~1.12, Theorems~5.2 and~5.5]{FR}. In the power structure on stack classes the series for~$S$ is the series for~$\mathbb A^2$ raised to~$[S]/\mathbb L^2$, since each is the punctual series raised to the class of the surface. The plane product is
\begin{equation*}
 \prod_{j,m\ge1}(1-\mathbb L^{2-m}T^j)^{-1}
 =\Exp\left(\frac{\mathbb L^2}{\mathbb L-1}\frac{T}{1-T}\right)\,.
\end{equation*}
The product is read in the dimension completion, expanding the geometric sum in inverse powers of~$\mathbb L$. Raising to the indicated power multiplies the plethystic argument by~$[S]/\mathbb L^2$. Since~$[S]=1+b_2(S)\mathbb L+\mathbb L^2$ by the blow-up formula or the ruling, realization gives~\eqref{eq:zero} with~$\mathbb L\mapsto q$. The plethystic logarithm now gives~$s[T^n]\Log Z_S=sP(S)/(q-1)=-P(S)/y$ for every~$n\ge1$, precisely the diagonal in~\eqref{eq:attract}.
\end{proof}

Proposition~\ref{prop:diagonal} compares length~$n$ with charge~$n\delta$. The map in~\eqref{eq:charge} sends the length class to~$-n\delta$ because of the shift. Thus the agreement is independent of Theorem~\ref{thm:comparison}. The quiver diagonal also agrees with the toric computation of Descombes~\cite[Proposition~3.5(i), (3.11)]{Des} after~$\mathbb L^{1/2}\mapsto-y$. Here the polygon has one interior lattice point and~$N$ boundary points, with~$N-2=b_2(S)$.

\subsection{Lines and fibers}
We now compare moduli spaces for a few curve classes directly. For a divisor class~$\beta$ we write~$|\beta|=\PP(H^0(S,\OO_S(\beta)))$ for the space of lines of sections.

\begin{proposition}\label{prop:fiber}
Let~$\beta$ be the class of a line on~$\PP^2$, a ruling fiber on~$\FF_0$, or a fiber of the pencil through the first center on a blow-up in Section~\ref{sec:local}. Put~$m=h^0(S,\OO(\beta))$. For compactly supported pure one-dimensional sheaves on~$X=\Tot(K_S)$ with projected cycle class~$\beta$ and Euler characteristic one, the~$H$-semistable moduli space consists of stable sheaves and is isomorphic to~$|\beta|$. Its Behrend-weighted Euler characteristic is~$(-1)^{m-1}m$.
\end{proposition}
\begin{proof}
A member of~$|\beta|$ is a smooth rational curve or two transverse rational curves, since the other centers lie on distinct fibers. We have~$m=3$ on the plane and~$m=2$ otherwise.

The proof of Proposition~\ref{prop:local} applies in dimension one, where twisting by~$-H$ lowers the constant of the monic reduced polynomial by one. In particular the field vanishes and the same Ext vanishing identifies the semistable stacks in families. A semistable surface sheaf of this class has a section since~$\chi=1$. Its image is the structure sheaf of a nonempty subcurve of the reduced support cycle~$C\in|\beta|$, by purity and generic multiplicity one. A proper subcurve would have Euler characteristic one and smaller degree, contradicting semistability. The remaining quotient has length zero. Conversely any proper subsheaf of~$\OO_C$ with full cycle has smaller Euler characteristic, and one supported on a single component must vanish at the node, giving Euler characteristic at most zero. Thus~$\OO_C$ is stable. 

The universal curve gives a proper bijection to the surface moduli, which is smooth of dimension~$1+\beta^2=m-1$ by the Ext calculation and Riemann--Roch. The map is quasi-finite and proper, hence finite. It is birational in characteristic zero and the target is normal, so it is an isomorphism. The numerical formula follows from~\cite[Proposition~1.8(i)]{Beh}.
\end{proof}

\begin{example}\label{ex:curves}
We describe quiver quotients for the moduli spaces in Proposition~\ref{prop:fiber}. In the original vertex numbering use the ordered supports~$(2,3)$, $(1,2)$, $(2,3)$, $(1,2)$ and~$(4,5,6)$, in the surface order of Section~\ref{sec:local}. In the first four cases put the spaces~$H^0(\OO_C)$ and~$H^0(\OO_C(\beta))$ at the two vertices. Use a basis of~$H^0(\OO(\beta))$ for the~$m$ parallel arrows, acting by restriction and multiplication. The two dimensions are~$1,m-1$ by the divisor sequence and~$H^1(S,\OO_S)=0$. All other spaces are zero. Weight~$(m-1,-1)$ imposes surjectivity of the combined map, so the quotient parametrizes kernel lines in~$H^0(\OO(\beta))$. The divisor sequence identifies the kernel with the equation of~$C$.

For~$\dP_3$ choose the boundary numbering so that~$\beta=D_4+D_5$. Insert~$H^0(\OO_C(D_4))$ at vertex~$5$. Restriction from~$H^0(\OO(D_4))$ is an isomorphism by acyclicity of~$\OO(-D_5)$, so this space has dimension one. The dimensions at~$4,5,6$ are now~$(1,1,1)$. The two short arrows multiply by the component sections. The shortcut uses a section completing their product to a basis of the pencil. Weight~$(2,-1,-1)$ imposes generation at vertex~$4$. The first arrow is nonzero and the pair consisting of the composite and the shortcut is nonzero. Normalizing the first arrow gives the same quotient by kernel lines. All these descriptions are algebraic in families by the universal quotient on~$|\beta|$.

These weights are specified on the support. No nonzero proper subdimension of~$(1,m-1)$ or~$(1,1,1)$ has weight zero for its respective test. Thus a generic extension and perturbation fixing the total weight preserves the signs in the box. Definition~\ref{def:eta} applies, and only the linear term of the logarithm contributes since every nonconstant factor would have weight zero. In both cases~$\chi_Q(a,a)=2-m$ for the displayed dimension vector~$a$.

The induced quivers in Figure~\ref{fig:quivers} are acyclic, so the trace function vanishes on the whole representation space in these dimensions. A one-dimensional vertex splits the scalar gerbe. The trivial-potential normalization therefore gives
\begin{equation*}
 s\,t^{2-m}\frac{P(\PP^{m-1})}{q-1}=t^{1-m}P(\PP^{m-1})\,.
\end{equation*}
At~$y=1$ this gives~$3$ for lines and~$-2$ for fibers. The unbarred attractor invariant of every one of these mixed vectors vanishes by~\eqref{eq:attract}. These computations identify particular stable quotients without constructing a stability comparison for all rank-zero classes.
\end{example}

\subsection{A moving curve on a weak del Pezzo surface}\label{sec:weak}

The ampleness used in Proposition~\ref{prop:fiber} can fail. The sixth model in~\cite[Theorem~1.2]{Xing} concerns~$\pdp_2$, obtained by blowing up a point of the first exceptional curve on~$\FF_1$. We now set~$S=\pdp_2$ and~$X=\Tot(K_S)$. Here~$-K_S$ has degree zero on a curve. We give a separate numerical comparison, using any ample polarization on~$S$. Write~$\ell,E_1,E_2$ for the pullback of a plane line and the total exceptional classes. The strict transform~$C=E_1-E_2$ is a rational curve with~$C^2=-2$ and~$K_S|_C\simeq\OO_C$.

\begin{proposition}\label{prop:weak}
Let~$C$ be the strict transform of the first exceptional curve on~$\pdp_2$, and fix any ample polarization on this surface.

For every integer~$k$, the stable compactly supported pure one-dimensional sheaves on~$X$ with projected cycle class~$C$ and Euler characteristic~$k+1$ have moduli space~$\mathbb A^1$. Their compactly supported Behrend-weighted count is~$-1$.
\end{proposition}
\begin{proof}
Every effective cycle in this class contains~$C$ by negative intersection. The remainder has ample degree zero and is empty. The pushforward is pure because its zero-dimensional torsion would be invariant. It has generic length one on~$C$, so multiplication by the ideal of~$C$ has zero-dimensional image and vanishes. Hence it is~$\OO_C(k)$, where the notation denotes the line bundle of degree~$k$ on~$C\simeq\PP^1$. A field to its canonical twist is a scalar after fixing a trivialization. These sheaves are supported on the graphs in~$\pi^{-1}(C)=C\times\mathbb A^1$ and are stable, since a proper nonzero subsheaf has smaller Euler characteristic.

The same description holds in families. The surface sheaf~$\OO_C(k)$ has vanishing self-$\Ext^1$ by~$H^1(\OO_C)=H^0(\OO_C(C))=0$ and the divisor resolution locally. Thus its stable surface moduli is a reduced point at this class. Indeed every such surface sheaf is stable and the tangent space vanishes. Families are locally constant up to tensoring by a line from the base, by the scalar gerbe description of stable sheaves. The field is therefore a regular scalar on the base and scalar automorphisms act trivially on it. This gives the stated smooth affine line. Its Behrend function is~$-1$ and its compactly supported Euler characteristic is one.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.46\linewidth}
\centering
\begin{tikzpicture}
  \tikzset{qextra/.style={qarrow,draw=cutink,line width=1.08pt}}
  \qvertex{1}{-2.05}{.4}
  \qvertex{2}{0}{1.43}
  \qvertex{3}{2.05}{.4}
  \qvertex{4}{1.2}{-1.3}
  \qvertex{5}{-1.2}{-1.3}
  \qedge{qarrow}{1}{2}{a}{bend left=19}{midway}
  \qedge{qarrow}{1}{2}{b}{bend right=12}{pos=.59}
  \qedge{qarrow}{2}{3}{c}{bend left=19}{midway}
  \qedge{qarrow}{2}{3}{d}{bend right=12}{pos=.41}
  \qedge{qarrow}{3}{4}{e}{}{midway}
  \qedge{qarrow}{3}{5}{f}{}{pos=.34}
  \qedge{qarrow,qover}{4}{1}{g}{}{pos=.66}
  \qedge{qarrow}{4}{5}{h}{}{midway}
  \qedge{qarrow}{5}{1}{i}{}{midway}
  \qouter{qarrow}{5}{2}{j}{(-3.9,-1.52)}{(-3.66,2.34)}{pos=.51}
  \qouter{qarrow}{2}{4}{k}{(3.66,2.34)}{(3.9,-1.52)}{pos=.49}
  \qedge{qextra}{1}{3}{l}{bend left=8}{midway}
  \qedge{qextra}{3}{1}{m}{bend left=8}{midway}
  \pgfresetboundingbox
  \path[use as bounding box] (-3.42,-1.67) rectangle (3.42,1.8);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.51\linewidth}
\caption{The quiver of~$\pdp_2$ with the numbering of~\cite[Figure~6]{Xing}. Compared with~$\dP_2$ in Figure~\ref{fig:quivers}, it has two extra arrows, drawn with heavy lines. They form the two-cycle~$\mathtt l:1\to3$, $\mathtt m:3\to1$. Their contributions to the skew Euler form cancel.}
\label{fig:weak}
\end{minipage}
\end{figure}

To compare Proposition~\ref{prop:weak} with~\cite[Theorem~1.2]{Xing} and relate the signs to Xing's vertex order, use the numerical coordinates
\begin{equation*}
 (D_1,\ldots,D_5)=(\ell-E_2,\ell-E_1,E_1,\ell-E_1-E_2,E_2),\qquad
 B_j=\sum_{i<j}D_i\,.
\end{equation*}
Here~$\delta=(1,1,1,1,1)$ and~$e_1,\ldots,e_5$ refer to the weak quiver in Figure~\ref{fig:weak}. The displayed~$D_j$ are the divisor classes from the smooth two-point blow-up in cyclic order, transported by matching the pullback of the plane line and the two total exceptional classes. They serve here only as numerical classes. Set~$\mathbf H=e_1+e_3$, $\mathbf K=e_2+e_4+e_5$. The intersections~$(B_j\cdot C)_j=(0,-1,0,-1,-1)$ give the \emph{unshifted} Euler vector
\begin{equation*}
 u(k)_j=\chi_S(\OO(-B_j),\OO_C(k)),\qquad u(k)=(k+1)\delta-\mathbf K\,.
\end{equation*}
Thus~$u(n)=n\delta+\mathbf H$ and~$-u(-n-1)=n\delta+\mathbf K$ for~$n\ge0$. Both attractor values in~\cite[Theorem~1.2]{Xing} are~$-y$, which equals~$t^{-1}P(\mathbb A^1)$ and specializes to~$-1$. The second family uses charge reversal. The geometric count thus agrees with the specialization in these coordinates. We have not identified a common stability heart or orientation for the weak model. In particular, its moving curves would be lost by imposing scheme-theoretic support on the zero section.

\section*{Acknowledgements}
\pdfbookmark[1]{Acknowledgements}{ack}
\begin{samepage}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, prepare the figures, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.
\end{samepage}

\begingroup
\pdfbookmark[1]{References}{refs}

\endgroup
\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}